\documentclass[a4paper,12pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{mathpazo}
\usepackage{tikz}
\usepackage{booktabs,microtype}
\definecolor{ink}{HTML}{183B54}
\definecolor{stem}{HTML}{007667}
\definecolor{accent}{HTML}{A33B16}
\usepackage{amsmath,amsthm,amssymb,mathtools,graphicx}
\usepackage[top=2.5cm,bottom=2.5cm,left=2cm,right=2cm]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=red,
urlcolor=blue,pdfencoding=auto,psdextra,pdfusetitle]{hyperref}
\usepackage[numbers,sort&compress]{natbib}

\usepackage{enumitem}
\setlist[itemize]{leftmargin=2em,itemsep=0.25em,topsep=0.35em}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.25em,itemsep=0.25em,topsep=0.35em}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\allowdisplaybreaks[1]
\hypersetup{pdfsubject={Graph burning and coverings of compact real trees}}

\title{The burning number conjecture\\is true for sufficiently large graphs}
\author{Astra, Claude and Carbon, directed by Igor Kortchemski\thanks{CNRS \& DMA, \'Ecole normale
sup\'erieure, PSL University, 75005 Paris, France.\\
\texttt{igor.kortchemski@math.cnrs.fr}}}
\date{\vspace{-1.5em}}
\hypersetup{pdftitle={The burning number conjecture is true for sufficiently large graphs}}

\begin{document}
\maketitle

\begin{abstract}
Bonato, Janssen and Roshanbin conjectured that every connected
graph on $n$ vertices can be burned in at most $\lceil\sqrt n\rceil$
rounds. We prove this conjecture for all $n>(10^{87}-1)^2$.
Our proof relies on a sharp covering theorem for compact real trees. The proof, with this explicit threshold, is formalized in Lean 4 with Mathlib.
\end{abstract}

\section{Introduction}\label{sec:1}

Let $G$ be a finite connected graph. At each round we may set fire to
one vertex of our choice. At the same time, the fire spreads to all
neighbours of the vertices that were already burning. Once a vertex is on fire, it remains so.
The \emph{burning number} $b(G)$ is the least number of rounds needed
to burn all the vertices of $G$.

Which connected graph with $n$ vertices takes the longest to burn?
Bonato, Janssen and Roshanbin~\citep{BJR} showed that the path on $n$
vertices has burning number $\lceil\sqrt n\rceil$ and conjectured that
this is the largest possible value. Norin and Turcotte~\citep[Theorem~1.2]{NT}
proved that $b(G)\le (1+o(1))\sqrt n$ as $n\to\infty$.
We prove the conjecture for all sufficiently large $n$.

\begin{theorem}\label{th:1}
Every finite connected graph $G$ on $n>(10^{87}-1)^2$ vertices satisfies
\[
 b(G)\le \lceil\sqrt n\rceil .
\]
\end{theorem}

\subsection{Covering real trees}\label{sec:1.1}

A fire started in round $i$ has $k-i$ rounds in which to spread.
Thus the question is whether we can cover the graph by one ball of
each radius $0,1,\ldots,k-1$. Following Norin and Turcotte, we consider
a continuous version of this problem.

Recall that a \emph{real tree} is a metric space in which any two points
are joined by a unique arc and this arc is isometric to an interval.
A \emph{finite metric tree} is obtained by replacing the edges of a finite
tree by intervals of positive lengths. We allow the tree reduced to a
single point. We write $\ell(T)$ for the length of $T$, that is, the sum
of its edge lengths in the finite case and the supremum of the lengths
of its finite metric subtrees in general. Write $B_T(x,r)$ for the
closed ball of centre $x$ and radius $r$ in $T$.

\begin{theorem}\label{th:2}
For every integer $k\ge10^{87}$ and every nonempty compact real tree
$T$ with $\ell(T)\le k^2$, one can find $x_0,\ldots,x_{k-1}\in T$ such that
\[
 T=\bigcup_{j=0}^{k-1} B_T\bigl(x_j,j+\tfrac12\bigr).
\]
\end{theorem}

The bound on the number of rounds is sharp for paths, and the bound
on the length is sharp for intervals.
To pass from Theorem~\ref{th:2} to Theorem~\ref{th:1}, we shall use the
fact that even when $n=k^2$, a spanning tree has only $k^2-1$ edges.
This leaves just enough room to move the centres to vertices.

\begin{proof}[Proof of Theorem~\ref{th:1} assuming Theorem~\ref{th:2}]
Recall first that $b(G)\le k$ if and only if $V(G)$ is covered by
graph balls of radii $0,1,\ldots,k-1$. Indeed, an ignition in round
$i$ reaches precisely the vertices at distance at most $k-i$ by round
$k$. Conversely, given such a cover, ignite the centres in decreasing
order of radius. If the intended centre is already burning, its fire
will still spread in time and we may ignite any unburnt vertex, if
one remains.

Set $k=\lceil\sqrt n\rceil$. The condition $n>(10^{87}-1)^2$ is
equivalent to $k\ge10^{87}$. A spanning tree of $G$ has only $n-1\le k^2-1$
edges. Give each edge length $k^2/(k^2-1)$ and apply Theorem~\ref{th:2}.
On restoring unit edge lengths, each vertex covered by the ball of
index $j$ lies at distance \emph{strictly less} than $j+1/2$ from its centre.
Moving the centre to a nearest vertex costs at most $1/2$. The new
distance is an integer strictly less than $j+1$, hence is at most $j$.
Distances can only decrease on passing to $G$.

To see sharpness, observe that on a path a ball of radius $j$ covers
at most $2j+1$ vertices. On an interval a ball of radius $j+1/2$
covers length at most $2j+1$. In both cases the sum of the bounds is
\[
  1+3+\cdots+(2k-1)=k^2,
\]
and equality is attained by placing the successive blocks end to end.
\end{proof}

\subsection{From random covers to prescribed radii}\label{sec:1.2}

Norin and Turcotte~\citep[Conjecture~6.3]{NT} asked whether every finite
metric tree of length at most $2\sum_{i=1}^k r_i$ can be covered by
balls of radii $r_1,\ldots,r_k$ whenever
\[
 0\le r_1\le r_2-r_1\le \cdots \le r_k-r_{k-1}.
\]
Theorem~\ref{th:2} gives the assertion for $r_i=i-1/2$ and every
$k\ge10^{87}$.

The proof of the asymptotic bound in~\citep{NT} relies on random covers
of metric trees. Wu and Lu~\citep[Theorem~1.3]{WL} proved the following
conjecture of Norin and Turcotte~\citep[Conjecture~6.1]{NT}. In the
normalization we shall use, every finite metric tree of length $L\ge2$
admits a random finite cover by balls of radii $(r_i)$ in $[0,1]$ such that
\[
 \E\big[\#\{i:r_i\in A\}\big]\le L\,|A|
 \qquad\text{for every Borel set }A\subseteq[0,1],
\]
where $|A|$ denotes Lebesgue measure.

To see the difficulty in deducing Theorem~\ref{th:2}, divide distances
by $k$. The prescribed radii are now the midpoints of the $k$ equal
subintervals of $[0,1]$. The estimate above controls the number of
radii exceeding $s$ in expectation. We need a \emph{single} cover
in which, simultaneously for every $s$, this number is at most the
number of prescribed radii exceeding $s$. Even a small loss matters.
On an interval of length $k$ we need the full diameter of every ball.

We decompose the tree into pieces of bounded length and allow
fractional choices of balls on each piece. We partition the range of
radii into intervals and bound the total weight of the balls in each
interval, summed over all pieces. If these bounds can be met with a
little room to spare, local integrality and a deterministic rounding
lemma give covers whose balls match distinct prescribed radii.

Otherwise, duality gives a measure on each piece and a bound on the
mass of a ball in terms of its radius. The same bound works on
\emph{all} the pieces. After a small rescaling this common bound $M$
satisfies $\int_0^1M\le1$, and the total difference between length
and mass is small. We retain pieces whose individual differences
are small, refining the others until their total length is negligible.

Two model measures explain the role of the common bound. Arc length
on an interval of length at least two has maximum ball mass $2s$ at
radius $s<1$, whereas
unit masses at the tips of a star with unit arms have maximum ball
mass one. Figure~\ref{fig:prices} shows their incompatibility with a
single bound of integral close to one.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round,font=\small]
  \draw[ink,line width=1.5pt] (0,2.4)--(4.4,2.4);
  \draw[stem,line width=4pt] (1.4,2.4)--(3,2.4);
  \fill[ink] (2.2,2.4) circle(1.7pt);
  \node[above] at (2.2,2.53) {$2s$};
  \node[below] at (2.2,2.23) {Arc length on an interval};
  \begin{scope}[shift={(2.2,.65)}]
  \foreach \a in {0,45,...,315}{
    \draw[ink,line width=.9pt] (0,0)--(\a:.78);
    \fill[accent] (\a:.78) circle(2.2pt);
  }
  \node[below] at (0,-.87) {Unit masses at the tips};
  \end{scope}
  \begin{scope}[shift={(6.7,-.02)},x=4.4cm,y=1.45cm]
  \fill[accent!11] (0,0)--(0,1)--(.5,1)--cycle;
  \fill[stem!10] (0,0)--(1,2)--(1,0)--cycle;
  \draw[ink,->] (0,0)--(1.11,0) node[right] {$s$};
  \draw[ink,->] (0,0)--(0,2.31) node[above] {$M(s)$};
  \draw[ink!50,densely dotted] (.5,0)--(.5,1) (1,0)--(1,2)--(0,2);
  \draw[stem,line width=1.1pt] (0,0)--(1,2);
  \draw[accent,line width=1.1pt,dashed] (0,1)--(1,1);
  \node[above,stem] at (.70,1.58) {$2s$};
  \node[above,accent] at (.24,1) {$1$};
  \node[below left] at (0,0) {$0$};
  \node[below] at (.5,0) {$1/2$};
  \node[below] at (1,0) {$1$};
  \node[left] at (0,1) {$1$};
  \node[left] at (0,2) {$2$};
  \end{scope}
\end{tikzpicture}
\caption{The largest mass of a ball of radius $0<s<1$ on an interval
of length at least two and on a star with arms of length one.
The shaded area is the integral of the larger of the two functions.}%
\label{fig:prices}
\end{figure}

Each of the two model prices integrates to one, whereas a common
upper bound has integral at least $\int_0^1\max(2s,1)\,ds=5/4$.
The quantitative estimates in Appendix~\ref{app:price} use this
distinction without classifying exact equality cases.

\subsection{Two geometric covering criteria}\label{sec:1.3}

A \emph{direction} at $v$ is a connected component of
$T\setminus\{v\}$. Its height is the supremum of the distances from
$v$ to its points. For $a>0$, denote by $C_a(T)$ the set of points
with at least two directions of height at least $a$. We call $C_a(T)$
the \emph{trimmed core} and count it as having one leaf if it is empty
or reduced to a point.

We use the following two covering criteria.

\begin{proposition}[Few leaves after trimming]\label{th:4}
Let $k\ge10^9$ be an integer and let $T$ be a finite metric tree of
length at most $k^2$. If $C_{k/1024}(T)$ has at most $10^{-8}k$
leaves, then $T$ admits the cover of Theorem~\ref{th:2}.
\end{proposition}

\begin{proposition}[Many distant points]\label{th:5}
Let $d\ge1$ and $k\ge10^{12}d$ be integers and put $R=k-1/2$.
Let $T$ be a finite metric tree of length at most $k^2$. If $T$
contains at least $k-d$ points at pairwise distances strictly greater
than $2(R-d)$, then $T$ admits the cover of Theorem~\ref{th:2}.
\end{proposition}

Section~\ref{sec:5} proves the first criterion by exploiting branch
points to compensate for the loss incurred when covering paths
separately. For the second, we first treat $k$ leaves at distances
greater than $2R$ in Section~\ref{sec:6}, then prove the full criterion
in Section~\ref{sec:7}. For related graph results, see Cox, Messinger
and Ojakian~\citep{CMO} on sufficiently large $p$-caterpillars for
fixed $p$, and Tan and Teh~\citep{TT} on spiders and path forests.

Sections~\ref{sec:3} and~\ref{sec:4} supply the mass inequality and
the finite covering duality. Section~\ref{app:explicit} combines them
with the two criteria to prove Theorem~\ref{th:2} for $k\ge10^{87}$.
The deterministic rounding and quantitative price estimates are
proved in Appendices~\ref{app:rounding} and~\ref{app:price}.

It suffices to prove the covering theorem for finite metric trees.
Indeed, for a compact real tree $T$ and each $y\in T$, the set of
tuples of $k$ centres covering $y$ with the prescribed radii is closed
in $T^k$. Each finite collection of these sets has nonempty
intersection by applying the finite theorem to the hull of the
corresponding points. Compactness gives a tuple covering all of $T$.
This reduction preserves the same value of $k$ and hence the explicit
threshold. It remains to determine whether the burning number
conjecture holds for every $n$ and whether the more general lists
of radii in~\citep[Conjecture~6.3]{NT} suffice.

\subsection{AI use and formal verification}

Igor Kortchemski directed the AI-assisted investigation of the burning
number conjecture that led to this paper. The investigation was
underway by 10 December 2026. By 13 December, the broader project
had recorded 289 claims, including reductions, partial results and
counterexamples.

The argument for separated leaves in Section~\ref{sec:6} grew out
of consultations with ChatGPT. OpenAI models working in Codex
developed the idea of using a common price function for all the
pieces of the tree, the sweeps in Section~\ref{sec:5} and the
extension of the separated-leaf argument to nearly maximal sets
of distant points in Section~\ref{sec:7}.

On 12 December, a first quantitative proof of
Theorem~\ref{th:2} gave the threshold $k\ge10^{6660}$.
The following day, successive refinements lowered this threshold
to $10^{136}$, then $10^{124}$ and finally $10^{87}$.
The last improvement combined the results of two separate ChatGPT
consultations, one on simultaneous rounding and the other on
stability in the mass inequality, with a sharper estimate for the
total length of the atypical pieces.

OpenAI's GPT-6.3 Astra contributed to the development of the proof
and surveyed the literature. OpenAI Codex drafted and revised
the manuscript. Anthropic's Claude coordinated part of the
mathematical review. Moonshot AI's Kimi K3.1 Pro and Google's
Gemini Carbon independently reviewed the arguments leading to
the explicit bound. In an earlier version of the proof, Gemini
Carbon supplied a missing justification for the order in which
the subtrees of a decomposition could be joined.

The proofs use no numerical search or computer-generated certificates.
Theorems~\ref{th:1} and~\ref{th:2}, with the explicit thresholds stated
here, are proved in Lean~4 at
\href{https://github.com/igor-kortchemski/burning-number-conjecture}{github.com/igor-kortchemski/burning-number-conjecture}.
The proofs use only the axioms \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}, and Lean's Comparator checks the two theorems
against a separate file that states them with Mathlib definitions only.
The formalization also proves every numbered result used in the proof,
Lemma~\ref{lem:tail-rounding} in the case of pieces of one tree, which is
the case used in Section~\ref{app:explicit}. The remarks on sharpness
after Theorem~\ref{th:2} are not formalized.

OpenAI Codex first formalized the theorems for sufficiently large $n$
and $k$, then most of the explicit argument, with Kimi~K3.1~Pro and
GPT-6.2 Sol writing proofs. Claude Code coordinated the rest of the
campaign, in which Kimi~K3.1~Pro and GPT-6.2 Sol proved the remaining
parts of Section~\ref{app:explicit} and Appendices~\ref{app:rounding}
and~\ref{app:price}, and Claude audited each result and the coverage of
the numbered results. Gemini Carbon reviewed the two Lean statements,
GPT-6.2 Sol audited them independently.

\section{Preliminaries on trees}\label{sec:2}

We write $[x,y]$ for the geodesic from $x$ to $y$. The \emph{hull}
or \emph{span} of a nonempty set is the smallest closed connected
subtree containing it. We call the closure of a component of the
complement of a closed subtree a \emph{graft} on that subtree.
The unique common point of the graft and the subtree is its
\emph{attachment}. Projection onto a closed subtree fixes the points
of the subtree and sends every other point to the attachment of its
graft.

We call $2r$ the \emph{width} of a ball of radius $r$. In the covering
problem of Theorem~\ref{th:2}, the \emph{label} $j$ stands for the ball
of radius $j+1/2$ and width $2j+1$. We may use each label once. We can
always place the centres of any unused balls arbitrarily.

\begin{lemma}\label{lem:balls}
Projection onto a closed subtree of a compact real tree does not
increase distances. Every nonempty set of diameter at most $w$ is
contained in a ball of width $w$. A finite family of closed balls with
centres $x_i$ and radii $r_i\ge0$ has nonempty intersection as soon as
$d(x_i,x_j)\le r_i+r_j$ for all $i,j$.
\end{lemma}
\begin{proof}
If two points have different projections, the geodesic between them
contains the geodesic between their projections. This proves the
first assertion.

Choose $x,y$ in the closure of the set realizing its diameter
$D\le w$. If a point of the set projects onto $[x,y]$ at distance $t$
from $x$, its distance to its projection is at most $\min(t,D-t)$.
It thus lies within $D/2$ of the midpoint of $[x,y]$.

For the last assertion we use the Helly property of subtrees. Root
the tree and, for each of finitely many pairwise intersecting compact
subtrees, project the root onto that subtree. Choose a subtree whose
projection is deepest. For any other subtree, the path from the root
to a point in their intersection contains both projections. The
deeper projection therefore belongs to both subtrees, proving the
claim. Apply this to the balls, which intersect pairwise by the
hypothesis on their centres.
\end{proof}

All decompositions and measure arguments below concern finite metric
trees. We use their usual arc-length measure. The final passage to
compact real trees will use compactness of the space of centres.

\begin{lemma}[Leaves after trimming]\label{lem:trimmed-core}
Let $T$ be a union of $m$ subtrees whose pairwise intersections have
zero length, and let $a>0$. Suppose that every point of each good
piece is at distance strictly less than $a$ from a chosen diameter
of that piece. If the other pieces have total length $L_{\rm bad}$,
then the trimmed core $C_a(T)$ has at most
\[
 2m+L_{\rm bad}/a
\]
leaves, with the convention that an empty or one-point core has one
leaf.
\end{lemma}
\begin{proof}
The core is closed: it is the union of the middle parts of paths
between leaves, with length $a$ removed from each end. It is connected
when nonempty, since any point between two core points again has
two directions of height at least $a$. If it is nontrivial, each core
leaf $x$ has an outward direction $U_x$ disjoint from the core and
containing a segment of length $a$ from $x$. These directions and
segments are pairwise disjoint.

Choose a diameter in every piece, including the bad pieces.
At most $2m$ of the directions $U_x$ contain any endpoint of these
diameters. For any remaining $U_x$, every piece meeting $U_x$ must
also meet its complement, since its diameter endpoints lie outside
$U_x$. It therefore contains an initial segment from $x$ into $U_x$.
Two such segments overlap in positive length, so only one piece
meets $U_x$. This piece contains its whole private segment, whose
far endpoint is at distance at least $a$ from the chosen diameter.
It must therefore be bad. The disjoint private segments in bad
pieces account for at most $L_{\rm bad}/a$ further leaves.
The bound also holds for a trivial core.
\end{proof}

\section{A mass bound and two-ball covers}\label{sec:3}

Let $\sigma$ be a finite nonnegative Borel measure on a finite metric tree.
We call a nondecreasing, right-continuous and integrable function
$M$ on $(0,1)$ a \emph{price} for $\sigma$ if
\[
  \sigma(B(x,s))\le M(s)
  \qquad\text{for every }x\text{ and every }0<s<1.
\]
We shall be interested in the largest possible mass of a tree of
given length when the price is prescribed.

\begin{lemma}[Mass bound]\label{th:6}
Let $S$ be a finite metric tree of length $0<l<\infty$ and let $M$
be a price for a measure $\sigma$ on $S$. Set $F(r)=\int_0^r M(s)\,ds$.
Then
\begin{equation}\label{eq:3.1}
  \sigma(S)r^2\le l F(r)
  \qquad\text{for } 0<r\le\min(1,l/2).
\end{equation}
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{th:6}]
By the exact random-cover
theorem of Wu and Lu~\citep[Theorem~1.3]{WL}, there is a random finite
list of radii $(R_i)$ with which $S$ can be covered and whose expected
counting measure is dominated by $(l/r^2)\,ds$ supported on $[0,r]$.
In particular, almost surely no radius is zero or one, so all prices
are defined. For every such covering list,
$\sigma(S)\le\sum_iM(R_i)$, regardless of the choice of centres.
Taking expectations gives
$\sigma(S)\le(l/r^2)\int_0^rM(s)\,ds$, as required.

\end{proof}

\subsection{Covering with one or two balls}\label{sec:3.1}

To control near equality, we vary the radii of two balls while
keeping their sum fixed. We use the following version of a construction
of Norin and Turcotte~\citep[Lemma~3.3]{NT} and Wu and Lu~\citep[Lemma~3.6]{WL}
for finite metric trees. A \emph{split} of a tree is a decomposition
into two closed connected subtrees intersecting at a single point.

\begin{lemma}\label{lem:split}
Let $S$ be a finite metric tree of length $0<l<\infty$ admitting
a split into two subtrees of lengths at most $\lambda$. There exist
$A\ge B\ge0$ such that
\[
  3A+B=l,\qquad A\le\lambda/2,\qquad S_*:=A+B\le l/2
\]
and such that $S$ can be covered both by one ball of radius $S_*$
and, for every $0\le t\le B$, by two balls of radii $A+t$ and $B-t$.
\end{lemma}

\begin{proof}
Put $\lambda'=\min(\lambda,l)$. The tree $S$ is
$\lambda'$-minimal in the terminology of Norin and Turcotte: it has
length at least $\lambda'$ and splits into two parts of lengths at
most $\lambda'$. Apply their Lemma~3.3~\citep{NT} and denote its
parameter by $a$. Set $A=l/4+a$ and $B=l/4-3a$.
The bounds $0\le a\le\min(\lambda'/2-l/4,l/12)$ give all the
asserted inequalities, and their covering assertions give the
radii $A+t,B-t$ for $0\le t\le B$ and the single radius $A+B$.
\end{proof}

\section{Fractional covers and a common price}\label{sec:4}

\subsection{Decomposition of the tree}\label{sec:4.1}

\begin{lemma}[Packing and decomposition]\label{lem:decomposition}
A finite metric tree of length $L$ has a radius-$u$ cover with at
most $\max(1,2L/u)$ centres, for every $u>0$.
If $L\ge B>0$, it is a union of $m\le L/B$ subtrees of lengths in
$[B,3B]$, whose lengths sum to $L$. The pieces can
be ordered so that each new piece meets the preceding union at a
single point.
\end{lemma}
\begin{proof}
Choose a maximal set of points at mutual distances greater than $u$.
Their radius-$u$ balls cover the tree. If there are at least two
points, their radius-$u/2$ balls are disjoint and each contains a
segment of length $u/2$, proving the first assertion.

For the second, root the tree and choose a deepest point whose
descendant subtree has length at least $B$. Such a point exists:
descendant length is affine on each open edge, and its value at a
vertex is at least each one-sided limit. If this subtree has length
$B$, remove it, retaining its attachment. Otherwise each forward
direction has length at most $B$; accumulate directions until their
total length lies in $[B,2B]$ and remove them, again retaining the
attachment. Repeat until the remainder has length less than $B$,
and adjoin it to the last piece. Each removal takes length at least
$B$, and reversing the removals gives the required order.
\end{proof}

\subsection{Local integrality}\label{sec:4.2}

Fix finitely many demands on each of finitely many pieces. For each
allowed radius, retain one ball for every possible intersection with
the demands of its piece. These finitely many balls are the
\emph{columns}; a column covers demands only on its own piece.

The following is the integrality property used
in~\citep[Lemma~2.18]{WL}, following Tamir~\citep{Tamir}.

\begin{lemma}[Local integrality]\label{lem:local-integrality}
On a finite metric tree, every nonnegative fractional cover of a
finite set of demands by finitely many balls dominates a convex
combination of incidence vectors of covers by the same balls.
\end{lemma}
\begin{proof}
Root the tree and choose a deepest demand $x$. The traces of balls
containing $x$ on the demands are nested. To see this, project a
ball centre onto the root-to-$x$ path at $a$ and decrease its radius
by the distance moved. The new radius is at least $d(a,x)$, so the
new ball covers every demand below $a$. For all other demands the
path from the old centre passes through $a$, so the trace is
unchanged. For two projected centres $a,b$, with $a$ above $b$,
the ball at $b$ contains the ball at $a$ if its radius is at least
the radius at $a$ plus $d(a,b)$. Otherwise its trace is contained in
the other trace, since every demand below $a$ is already covered
by the ball at $a$.

Assign arbitrary nonnegative costs to the columns and let $\delta$
be the least cost of a column containing $x$. Subtract $\delta$
from all such costs and delete $x$. The fractional cost decreases
by at least $\delta$. By induction on the number of demands, the
remaining demands have an integral cover of no greater reduced
cost. Nestedness allows us to retain just one selected column
containing $x$; if none was selected, add one of reduced cost zero.
Restoring the original costs adds exactly $\delta$, proving that
some integral cover costs no more than the fractional one.
Finite-dimensional separation now gives the assertion.
\end{proof}

\subsection{One price for all pieces}\label{sec:4.3}

\begin{lemma}[A common price]\label{lem:common-price}
Let the allowed radii be $s_i=iz$, $1\le i\le b$, where $z>0$,
$r=bz<1$, and let $K>0$. Suppose there are no nonnegative column
weights satisfying
\[
 \sum_{a\ni x}u_a\ge1\quad\text{for every demand }x,
 \qquad
 \sum_{a:\,\operatorname{rad}(a)=s_i}u_a\le(1-z)Kz
 \quad(1\le i\le b).
\]
Then the pieces carry atomic nonnegative measures $\sigma_P$ with
\[
 \sum_P\sigma_P(P)>(1-z)K,
 \qquad
 \int_0^r M(s)\,ds\le1,
 \qquad
 M(s)=\max_P\max_{x\in P}\sigma_P(B_P(x,s)).
\]
In particular $M$ is a common nondecreasing right-continuous bound
on ball masses.
\end{lemma}
\begin{proof}
Finite linear programming duality gives nonnegative weights on the
demands, defining $\sigma_P$, and nonnegative numbers $v_i$ such that
\[
 \sum_P\sigma_P(P)>(1-z)Kz\sum_i v_i,
 \qquad
 \sigma_P(a)\le v_i
 \quad\text{for every column of radius }s_i.
\]
Since all ball traces were retained, replace each $v_i$ by $M(s_i)$.
Some demand has positive mass, so $z\sum_iM(s_i)>0$. Rescale all
measures to make this sum one. Monotonicity then gives the integral
bound. Finally, by Lemma~\ref{lem:balls}, $M(s)$ is the largest mass
of a subset of the demands in a single piece with diameter at most
$2s$. There are finitely many such subsets, proving
right-continuity.
\end{proof}

\section{Covering a tree with few leaves after trimming}\label{sec:5}

On an interval, we can use the whole diameter of each ball. Two
difficulties arise when we try to do the same on a tree. A branch
near the end of a covered interval may force the next ball to
overlap the preceding one. Moreover, if we cover several components
separately, we may lose part of the last diameter used on each of
them. We control the first loss by averaging over the available radii.
To compensate for the second, we take advantage of the length we
save by covering several long branches near their common origin
with a single ball.

\begin{proof}[Proof of Proposition~\ref{th:4}]
We return to the original distances. Recall that $k\ge 10^9$ and
$\ell(T)\le k^2$. Set
\[
 a=\frac{k}{1024},\qquad b=3a,\qquad H=4a=\frac{k}{256}.
\]
Write $C=C_a(T)$ for the trimmed core and $q$ for its number of
leaves. By assumption $q\le 10^{-8}k$.

\subsection{Cutting the tree near branch points}\label{sec:5.1}

Recall that $C$ is the union of the middle parts of the paths
between leaves of $T$, obtained by removing a length $a$ at each
end. If $C$ is empty or reduced to a point, $T$ has diameter at
most $2a$ and the largest ball suffices. Otherwise $C$ is a
nontrivial subtree. Every graft on $C$ has height at most $a$.
Indeed, if $y$ were farther than $a$ from its projection $x$ on $C$,
a point of $(x,y)$ sufficiently close to $x$ would have two
directions of height at least $a$, contradicting the choice of $x$.

We decompose $T$ into $s$ \emph{cut pieces} and $t$ \emph{final
components}, intersecting only at points. Put $N=s+t$. Each cut
piece will fit in a single ball. What we gain by covering it is
the difference between its length and its diameter. In each final
component every point will be within distance $H$ of a diameter.

\paragraph{Choice of the cuts.}
Call a vertex of $C$ \emph{heavy} if at least three directions in
$C$ have height at least $b$ there. Write $\mathcal H$ for the set
of heavy vertices. If $\mathcal H$ is empty, take $T$ as the only
final component, with no cut pieces. We verify the height bound
below. Otherwise choose a maximal set $S=\{v_1,\ldots,v_s\}$ of
heavy vertices at mutual distances greater than $2b$. Every heavy
vertex lies within $2b$ of $S$, and $s\le q-2$ by the degree sum
formula for $C$.

Choose $R\in(4b,5b)$ avoiding all distances from $S$ to vertices
of $C$ and all half-distances between centres. Let
$U=\{x\in C:d(x,S)\le R\}$, and write $c$ for its number of
components. Assign each point of $U$ to a nearest centre, breaking
ties by a fixed order, and take closures to obtain cells $V_i$.
Assignment to $v_i$ persists along the path towards $v_i$, so each
cell is a subtree. After finitely subdividing edges, the assignment
is constant on each open edge. Distinct cells therefore meet only
at finitely many points. Each cell lies in $B_C(v_i,R)$ and contains
$B_C(v_i,b)$, so it contains a tripod with three arms of length $b$.

Every component of $C\setminus U$ has at most two attachments to
$U$. Three attachments would give a branch point outside $U$ with
three directions reaching centres, making it heavy. Absorb each
one-attachment component of height less than $b$ into the cell at
its attachment, and retain the other components. The regular choice
of $R$ makes each boundary point nonbranching and places it in a
unique cell. At every retained boundary point the outward direction
in $C$ has height at least $b$. Indeed, for a component with two
attachments it leads to a centre in another component of $U$.

Let $t_1,t_2$ be the numbers of retained components with one and two
attachments. Each component of the first type contains a distinct
leaf of $C$, so $t_1\le q$. Contracting the components of $U$ gives
$t_2=c-1$. Thus, with $t=t_1+t_2$,
\[
 N=s+t\le s+q+c-1\le3q.
\]
Restore every original graft on $C$ to an incident piece, choosing
one when its attachment is shared. The enlarged cells are the cut
pieces, and the enlarged retained components are the final components.
Their lengths sum to $\ell(T)$. Each cut piece lies within distance
$R+b+a$ of its centre, and therefore has diameter less than
$12b+2a=38a<3k/4$.

\paragraph{The gain from the cuts.}
Let $G$ be the sum, over the cut pieces, of the difference between
length and diameter, with $G=0$ if $s=0$. Suppose $s\ge1$. We shall
bound $G$ from below by counting disjoint segments near the centres
and near the boundary of $U$.

Choose a diameter in each cut piece and let $D$ be their union.
The complement of $D$ in the cut pieces has length $G$. Since the
centres are more than $2b$ apart, their tripods of arm length $b$
are disjoint and lie exclusively
in their respective cells. A diameter uses at most two arms,
so these tripods contribute at least $bs$ to $G$.

Every boundary point $x$ of $U$ satisfies
$d(x,\mathcal H)\ge R-2b>2b$. Root each component of $U$ at
one of its centres. For each retained boundary $x$, take the
rootward segment $I_x$ of length $b$ and the outward component
of $T$ beyond its inward endpoint. Within one component of $U$,
these outward components are pairwise disjoint. Otherwise the
last common ancestor of two boundaries would be within $b$ of
one of them. Its rootward direction would have height at least
$R-b>b$, and its other two directions would continue at least
$b$ beyond the respective boundaries. It would be heavy, a
contradiction. The segments $I_x$ are therefore all disjoint.

There are $e=t_1+2t_2\ge t$ such segments. A diameter meeting
$I_x$ in positive length has an endpoint in its outward
component. Hence within a component of $U$ each cut diameter can
meet at most two such segments in positive length. Diameters from
other components meet none in positive length. Thus at most $2s$
segments are accounted for. Each remaining segment contributes its full length
$b$ to $G$. Moreover, all these segments have distance at least
$R-b>3b$ from $S$, so they are disjoint from the centre tripods.
Adding the two savings gives
\begin{equation}\label{eq:5.1}
 G\ge b\bigl(s+\max(e-2s,0)\bigr)
   =b\max(s,e-s)
   \ge\frac{b(s+t)}3=\frac{kN}{1024}.
\end{equation}

Finally, every point of a final component is within distance $H=b+a$
of a fixed diameter. Otherwise its projection onto that diameter
would have three directions of height greater than $H$, including
the two along the diameter. The projection belongs to $C$, since
inside a height-$a$ graft at most one direction has height greater
than $a$. Removing the terminal graft portions leaves three
directions in $C$ of height greater than $b$. This is impossible
since the retained core components, including their boundaries,
contain no heavy vertex. The same argument applies when
$\mathcal H$ is empty and there is just one final component.

\subsection{Sweeping a shallow component}\label{sec:5.2}

Recall that the ball of label $j$ has width $2j+1$ and the widths
sum to $k^2$. By Lemma~\ref{lem:balls}, the image of a walk of
length at most $2j+1$ fits in this ball. Put $m=\lceil k/2\rceil$.
We call the labels $j\ge m$ \emph{high} and the others \emph{low}.

Identify a diameter of a final component with $[0,D]$. At each
attachment $x$, let $E_x$ be the total graft length and $h_x$ its
maximum height. Then $h_x\le\min(x,D-x,H)$, $h_x\le E_x$, and
the component has length $D+E$, where $E=\sum_xE_x$.

To sweep from the left, start at $c=0$. At each step we maintain
$c\le x-h_x$ for every remaining attachment. Given an available
width $w$ that fits in the remaining interval, put $u=c+w$ and
centre the ball at the midpoint of $[c,u]$. It covers every graft
with $x+h_x\le u$. Remove these grafts and set
\[
 c'=\min\bigl(\{u\}\cup\{x-h_x:x+h_x>u\}\bigr),
\]
where $x$ ranges over the attachments still under consideration.
The next step starts at $c'$. The difference $u-c'$ is the
\emph{overlap} (Figure~\ref{fig:sweep}). It is at most $2H$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round,font=\small]
  \draw[ink,line width=1pt] (0,0)--(12.4,0) (7.65,0)--(7.65,2.1);
  \draw[stem,line width=2.1pt] (.5,0)--(8.5,0) (7.65,0)--(7.65,.85)
    (2.65,0)--(2.65,1.05)--(2.25,1.35) (2.65,1.05)--(3.1,1.25);
  \draw[accent,dashed,thin] (5.55,0)--(5.55,2.1)--(9.75,2.1)--(9.75,0);
  \draw[accent,thin] (5.55,-.65)--(5.55,-.87)--(8.5,-.87)--(8.5,-.65);
  \node[below,accent] at (7.025,-.87) {overlap};
  \fill[stem] (.5,0) circle(2pt) node[below=2pt,text=black] {$c$};
  \fill[stem] (4.5,0) circle(2pt) node[above=3pt,text=black] {$c+w/2$};
  \fill[accent] (5.55,0) circle(2pt) node[below=2pt,text=black] {$c'=x-h_x$};
  \fill[ink] (7.65,0) circle(2pt) node[below=2pt,text=black] {$x$};
  \fill[stem] (8.5,0) circle(2pt) node[below=2pt,text=black] {$u$};
  \fill[ink] (9.75,0) circle(1.6pt) node[below=2pt,text=black] {$x+h_x$};
  \node[right,ink] at (7.72,1.2) {$h_x$};
  \fill[ink] (7.65,2.1) circle(1.9pt);
\end{tikzpicture}
\caption{A step of the sweep. The thick segments are covered by the
ball of width $w$. The ball misses the tip of the graft at $x$, so
the next step starts at $x-h_x$.}%
\label{fig:sweep}
\end{figure}

The same procedure applies from the right. The interval between
the two corrected endpoints, together with the remaining grafts, has
diameter equal to the length of the interval. The sum of the widths
used is the total advance of the two endpoints plus the sum of the
overlaps.

\paragraph{Bounding the overlaps.}
At each step choose an allowed width minimizing
\[
 \sum_{x:\,x-h_x<u<x+h_x}(u-x+h_x).
\]
This sum bounds the overlap. We shall verify in Section~\ref{sec:5.4}
that there are always at least $k/30$ choices. For an attachment of
height $h$, the positive contributions as $w$ varies are separated
by at least two and lie in $(0,2h)$. At most $1+(2h-t)/2$ exceed
$t\in[0,2h]$, so their sum is at most
$\int_0^{2h}(1+(2h-t)/2)\,dt=h(h+2)$. The average contribution of
this attachment is therefore at most $30h(h+2)/k$.

During a sweep with high labels an attachment can contribute to
this average at most twice. Indeed, the possible starting points
$c$ lie in an interval of length at most $k+2H$, whereas each step
advances by at least $k-2H$. We shall also sweep with low widths
in $[k/2,3k/4]$. In such a sweep an attachment contributes at most
once, since $k/4+2H<k/2-2H$.

\subsection{Choosing the remaining walks}\label{sec:5.3}

We shall leave part of the diameter to be covered by following a
walk that makes a return trip through each remaining graft. As this
counts each such graft twice, we want to leave as little graft length
as possible. Divide the diameter into thirds, assigning attachments
at division points to one part. Choose a third with least total graft
length. Write $L,R$ for the lengths to its left and right, so that
$L+R=2D/3$.

Sweep from the left with high labels until $u\ge L+H$ for the
first time, then from the right until $u\ge R+H$ in reversed
coordinates. Stop either sweep early if the remaining diameter is
less than $2k$. Thus every high width fits whenever a step is made.
Let $d$ be the final distance between the corrected endpoints.

If $d\ge5k$, both target endpoints were reached. The corrected
advances are at least $L-H$ and $R-H$, so $d\le D/3+2H$.
All possible left endpoints are at most $L+H+2k$, and all
possible right endpoints are at least $L+D/3-H-2k$ in the
original coordinates. Their separation is at least
$D/3-4k-2H\ge d-4k-4H>2H$.
Thus each attachment contributes to at most one of the two
high sweeps. The averaging bound gives
\begin{equation}\label{eq:5.2}
 \text{total overlap}\le \frac{60(H+2)}{k}E\le E/3.
\end{equation}
Every remaining graft is attached in the chosen third. Traverse
the remaining interval and make a return walk through these
grafts. The walk has length at most $d+2E/3$, so its length
plus the widths already spent is at most $D+E$.

If $d<5k$, continue from the left with low widths in $[k/2,3k/4]$
while the remaining diameter is at least $3k/4$. These widths
fit, and at most ten steps are needed, since each advances
at least $k/2-2H$. Each attachment contributes to at most four
high steps and one low step. The total overlap is therefore
at most $150(H+2)E/k\le E$. Keep the final set, of diameter
less than $3k/4$, for one ball. Its diameter plus the widths
spent is again at most $D+E$.

\subsection{Available labels and small sets}\label{sec:5.4}

We now check that at each step there are at least $k/30$ choices.
Even partway through the procedure, the high widths used sum to at most
\[
  2k^2/3+5kN+2Hk.
\]
Indeed, the sum of the lengths $L+R$ over the final components is
at most $2k^2/3$. The advance beyond these lengths is at most
$2(H+2k)<5k$ per component, and there are at most $k$ overlaps,
each at most $2H$.
Subtracting this bound from the initial high-width sum $k^2-m^2$
leaves more than $2k^2/30$. Since every width is less than $2k$,
more than $k/30$ high choices remain. The low band initially
contains at least $k/8-2$ indices, and at most $10N$ have been
used by its sweeps. It too has more than $k/30$ choices.

There are at most $N$ small sets to finish, including the cut
pieces, whose diameters are less than $38a<3k/4$. For each take
the smallest unused low width at least its diameter. At most
$11N$ low indices have been used, so each excess is at most
$22N+2\le24N$. These choices exist because
$3k/4+24N<k-1$. Their total excess is at most $30N^2$, and
at most $11N$ low indices have now been used.

\subsection{Completing the walks}\label{sec:5.5}

Let $W$ be the sum of unused widths and $A$ the total length
of the remaining walks, of which there are at most $N$.
Suppose first that $s\ge1$. For each final component the sum of
the widths already used and the remaining walk length is at most
the length of the component, up to the excess allowed for small
sets. On the cut pieces we gain $G$ before rounding. Thus
\[
 W-A\ge k^2-\ell(T)+G-30N^2\ge30N^2,
\]
where the last inequality follows from~\eqref{eq:5.1} and
$N\le3\cdot10^{-8}k$.

Use each remaining high width in full whenever some walk has
length at least $2k$. This preserves $W-A$. If high indices
remain when all walks are shorter than $2k$, discard them.
The remaining low widths then have sum at least
$m^2-11(k+1)N>2kN+30N^2$.
Thus in either case their sum exceeds the remaining walk length
by at least $30N^2$.

Use the largest available low width in full whenever a walk has
at least that length. Otherwise finish a walk with the smallest
available width that fits. Initially at most $11N$ low indices
are missing below the maximum. Using the maximum creates no
new gap, and finishing a walk creates at most one. Hence there
are never more than $12N$ gaps, and each of the at most $N$
completions wastes at most $24N+2\le26N$. The available surplus
therefore suffices throughout.

If $s=0$, there is just one final component. A short remainder
has already been covered. Otherwise there is a single remaining
walk, no rounding has occurred, and $W\ge A$. Cover this walk in
order with the unused widths. There is no loss between walks, and
any unused balls may be placed arbitrarily.
\end{proof}

\section{Covering a tree with \texorpdfstring{$k$}{k} separated leaves}\label{sec:6}

We turn to the distant-points criterion of Proposition~\ref{th:5}. In
this section we treat the case of $k$ leaves at pairwise distances greater
than $2R$, where $R=k-1/2$. Each of the $k$ balls must then cover
a different leaf. How can we also cover the part of the tree joining
the terminal branches?

We shall place the largest ball so that it covers the connecting tree
and one entire terminal branch. What remains of each other branch
will fit in a single smaller ball. The choice of the centre of the
largest ball thus depends on how we assign the smaller radii to the
leaves. We first describe a decomposition that will also be used in
Section~\ref{sec:7}.

\subsection{The subtree joining the terminal branches}\label{sec:6.1}

Let $T$ be a finite metric tree and $F$ the hull of $q\ge3$ marked
points $l_1,\ldots,l_q$ at pairwise distances greater than $2a$, where
$a>0$. If $l_i$ is a leaf of $F$, follow the path from $l_i$ towards
the rest of $F$ up to the first branch point of $F$ or up to distance
$a$, whichever comes first. Call the point reached the \emph{site}
$a_i$ of $l_i$, and call $[a_i,l_i]$ its \emph{stem}. We refer to $a$
as the cap on the stem length $h_i=d(l_i,a_i)$. For an internal mark
take $a_i=l_i$ and $h_i=0$.

The \emph{private tree} $T_i$ consists of the stem and the grafts on
$F$ attached to $(a_i,l_i]$. At an internal mark it is the singleton
$\{a_i\}$. Write $b_i=\ell(T_i)-h_i$ for the length off the stem.
Let $K$ be the hull of the sites and put
\[
 B=\ell(T)-\ell(F),\qquad E=\ell(F)-qa,\qquad
 z_i=a-h_i,\qquad Z=\sum_{i=1}^q z_i .
\]
The following estimates relate the deficits $z_i$ of the stems
to the excess length $E$ of the hull.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.14cm,y=1.14cm,line cap=round,line join=round,font=\small]
  \draw[ink,line width=1.6pt] (2,0)--(8,0);
  \draw[stem,line width=1.25pt] (0,0)--(2,0) (8,0)--(10,0) (5,0)--(5,1.2);
  \draw[stem,line width=1pt] (5,.38)--(5.4,.65)--(5.67,.65) (5.4,.65)--(5.56,.90);
  \draw[ink!75,dashed,line width=1pt] (6.6,0)--(6.6,-.54)--(7.05,-.86)
     (6.6,-.54)--(6.27,-.82);
  \draw[accent,line width=2.6pt] (4.2,0)--(5.8,0);
  \foreach \x/\y/\i in {0/0/1,5/1.2/2,10/0/3}{
    \fill[stem] (\x,\y) circle(2.15pt) node[above=2pt,text=black] {$l_{\i}$};
  }
  \foreach \x/\i in {2/1,5/2,8/3}{
    \draw[ink,fill=white,line width=.9pt] (\x,0) circle(2.25pt)
      node[below=2pt,text=black] {$a_{\i}$};
  }
  \node[above,stem] at (1,.08) {$h_1=a$};
  \node[above,stem] at (9,.08) {$h_3=a$};
  \node[ink,above] at (3,.06) {$K$};
  \node[left,stem] at (4.96,.68) {$h_2$};
  \node[below=1.5pt,accent] at (4.49,0) {$z_2$};
  \node[below=1.5pt,accent] at (5.51,0) {$z_2$};
\end{tikzpicture}
\caption{The hull $F$ of three marks. The middle stem stops at a
branch point, and the two highlighted intervals in $K$ each have
length $z_2=a-h_2$. The small fork above the line belongs to $T_2$.
The dashed graft attaches directly to $K$.}%
\label{fig:sites}
\end{figure}

\begin{lemma}\label{lem:sites}
The tree $F$ consists of $K$ with the stems attached at their sites.
We have
\[
 d(a_i,a_j)>z_i+z_j\quad(i\ne j),\qquad
 \ell(K)=E+Z,\qquad Z<E.
\]
In particular, if $\ell(T)\le qa+\Delta$, then
\begin{equation}\label{eq:6.1}
 Z+B\le\Delta,\qquad \ell(K)+2B\le2\Delta .
\end{equation}
Suppose in addition that the marks maximize $\ell(F)$ among admissible
$q$-tuples in a finite set containing every leaf of $T$. Then every leaf
of $F$ is a leaf of $T$, and the greatest distance from $a_i$ in $T_i$
is $h_i$.
\end{lemma}

\begin{proof}
We shall repeatedly use the following observation. The hull of $v\ge2$
points at pairwise distances greater than $2a$ has length greater
than $va$. Indeed, traverse each edge of the hull twice in a closed
walk and mark one visit to each point. Each of the $v$ cyclic gaps
has length greater than $2a$, and their sum is twice the length
of the hull.

The stems are disjoint by separation, and no other mark intervenes on
a stem. Removing the stems up to their sites therefore leaves exactly
$K$. Subtracting $h_i+h_j$ from $d(l_i,l_j)$ gives the asserted lower
bound on the distance between sites. Subtracting $\sum_i h_i$ from
$\ell(F)$ gives $\ell(K)=E+Z$.

Each site with $z_i>0$ has at least two directions in $K$ leading to
other sites, both of length greater than $z_i$. Indeed it is either
a branch point of $F$ reached before distance $a$ or an internal mark.
Thus the disjoint balls $B_K(a_i,z_i)$ have total length at least $2Z$
(see Figure~\ref{fig:sites}). There is a gap of positive length between
them, so $2Z<\ell(K)=E+Z$. Now use $E+B\le\Delta$ to obtain
\eqref{eq:6.1}.

Finally, if a graft attached beyond $a_i$ reaches farther from $a_i$
than $l_i$ does, we can replace $l_i$ by a leaf of that graft.
All distances from the replaced mark increase and so does the length
of the hull. This contradicts maximality and also rules out any
graft attached at $l_i$ when $l_i$ is a leaf of $F$. The same argument
applies if we maximize over separated tuples of leaves alone.
\end{proof}

The next estimate bounds what is left of a branch when a large
ball covers its initial part. The path from the root to the tip
may include a segment of the connecting tree.

\begin{lemma}\label{lem:remainder}
Suppose that a finite rooted metric tree has a deepest path of length
$L$ and total length $b$ off this path. For $p\ge0$, the hull of the
points at depth greater than $p$, if nonempty, has length at most
\begin{equation}\label{eq:6.2}
 L-p+2b.
\end{equation}
\end{lemma}
\begin{proof}
The projection of each such point onto the path has depth greater
than $p-b$. The hull uses at most $L-p+b$ of the path and at most
$b$ off it.
\end{proof}

\subsection{Assigning odd widths to the leaves}\label{sec:6.2}

In our application the marked leaves maximize the length of their
hull. If the ball of radius $R$ has centre $x\in K$, the estimate
in~\eqref{eq:6.2} suggests imposing the constraint
$d(x,l_i)\le R+c_i-2b_i$ when assigning width $c_i$ to $l_i$.
We first make these constraints compatible. We allow arbitrary
nonnegative charges $b_i$ and keep $R$ fixed throughout the induction.

\begin{lemma}\label{th:8}
Fix $R>0$. Let $F$ be the hull of $q\ge2$ leaves at mutual
distances greater than $2R$. Attach nonnegative numbers $b_i$ to
the leaves. If $E=\ell(F)-qR$ and $E+\sum b_i\le q/2$, there is
a distinguished leaf $l_h$ and a bijective assignment of the widths
$1,3,\ldots,2q-3$ to the other leaves so that, writing $c_h=2b_h$
and $c_i$ for the assigned widths,
\begin{equation}\label{eq:6.3}
d(l_i,l_j)-2R+2b_i+2b_j\le c_i+c_j\quad(i\ne j).
\end{equation}
Consequently there is $x\in F$ satisfying
\begin{equation}\label{eq:6.4}
d(x,l_h)\le R,\qquad d(x,l_i)\le R+c_i-2b_i\quad(i\ne h).
\end{equation}
\end{lemma}

\begin{proof}
We start with two estimates obtained by traversing each edge twice.
For any two chosen leaves, start the traversal at one and visit the
other first. The remaining $q-1$ gaps have lengths at least $2R$.
Thus $d(l_i,l_j)-2R\le2E$, so the left-hand side of~\eqref{eq:6.3}
is at most $2(E+\sum_i b_i)\le q$.

For the second estimate, let $S$ be a tree joining a root $o$ to
$m\ge2$ of the selected leaves, all different from $o$, and put
$e_i=d(o,l_i)-R+2b_i$ for these leaves. Start and end the traversal
at $o$, visiting a maximizer of $e_i$ first. The first and last
leaves are distinct. The $m-1$ gaps between successive leaves
use at least $2R(m-1)$ of the total length $2\ell(S)$. Bounding
the two endpoint charges by the sum of all the charges in $S$ gives
\begin{equation}\label{eq:6.5}
\max_i e_i+\min_i e_i\le2\big(\ell(S)-mR+\sum_{i:\,l_i\in S} b_i\big).
\end{equation}

We prove~\eqref{eq:6.3} by induction on $q$. For $q=2$ choose the
leaf with the larger charge as $l_h$. For the other leaf we have
$E+2b_i\le E+b_i+b_h\le1$, as required. Suppose $q\ge3$. We
may lengthen one pendant edge so that $E+\sum_i b_i=q/2$, since
shortening the edge again preserves~\eqref{eq:6.3}.

Suppress vertices of degree two. Choose a vertex such that every
incident branch contains at most $q/2$ selected leaves. Moving towards
a branch containing more than half the leaves gives such a vertex
after finitely many steps, since no step can be reversed. A branch
with $m$ leaves has weighted excess equal to its length minus $mR$
plus its leaf charges. These excesses sum to $q/2$, so some branch
has excess at least $m/2$.

If such a branch has $m<q/2$, discard it and take the hull of the
other $q'=q-m$ leaves. Its weighted excess is at most $q'/2$.
Apply induction and give the discarded leaves the remaining widths,
starting at $2q'-1\ge q$. The global pair bound handles every
pair involving a discarded leaf.

Otherwise $q=2m$ and an edge splits the leaves equally. Both endpoints
are admissible choices of the vertex above. If the preceding argument
applies at either, we are done. If it applies at neither, the branches
at each endpoint pointing away from this edge have total weighted
excess strictly below $m/2$. Indeed, each of these branches has fewer
than $m$ leaves. Moving a cut along the edge thus gives an interior
point $o$ at which both rooted sides have weighted excess $m/2$.

Order the two sides so that their minima of $e_i$ are $u\ge v$.
Apply the induction hypothesis to the hull of the leaves on the
first side, obtaining $l_h$. On the other side give width $2m-1=q-1$
to a leaf $l_j$ attaining $v$, and distribute the larger widths
arbitrarily. The only new pair for which $c_i+c_{i'}$ may be less
than $q$ is $l_h,l_j$. Their path passes through $o$, and~\eqref{eq:6.5}
on the first side gives $e_h\le m-u$. Consequently
\[
 d(l_h,l_j)-2R+2b_h+2b_j
   =e_h+v\le m-u+v\le m\le q-1\le c_h+c_j.
\]
This completes the induction.

The inequalities for pairs involving $h$ give $c_i\ge2b_i$ for $i\ne h$.
The balls centred at the leaves with the radii in~\eqref{eq:6.4} intersect
pairwise by~\eqref{eq:6.3}. Lemma~\ref{lem:balls} gives a common point.
\end{proof}

\subsection{Covering the connecting tree}\label{sec:6.3}

\begin{lemma}\label{th:9}
If $k\ge3$ and a finite metric tree of length at most
$k^2$ has $k$ leaves at mutual distances greater than $2R$, where
$R=k-1/2$, then it admits the cover of Theorem~\ref{th:2}.
\end{lemma}

\begin{proof}
Maximize the hull length over such leaf sets and apply
Lemma~\ref{lem:sites} with $a=R$. Write $S=\sum b_i$ and $B_c=B-S$
for the length of grafts attached directly to $K$. Then
\[
 E+S+B_c\le k/2,\qquad \ell(K)=E+Z,
 \qquad \ell\bigl(K\setminus\textstyle\bigcup_i B_K(a_i,z_i)\bigr)
 \le E-Z.
\]
The last bound follows from the disjoint site balls, whose total
length is at least $2Z$. Lemma~\ref{th:8} gives a distinguished
leaf $l_h$, the remaining odd widths $c_i$, and a point $x$
satisfying~\eqref{eq:6.4}. We may project $x$ onto $K$. This only
decreases the distances to the leaves, except possibly to the tip
of the stem containing $x$. Its new distance is $h_i\le R$,
so~\eqref{eq:6.4} still holds.

It remains to put all of $K$ within distance $R-B_c$ of $x$ while
preserving~\eqref{eq:6.4}, possibly changing the distinguished leaf.
If this distance bound fails, take a longest path in $K$ starting
at $x$, of length $D$. Put $O=\ell(K)-D$ and $t_0=D-(R-B_c)>0$.
Moving $x$ a distance $t_0$ along the path brings its far endpoint
within reach. We continue just far enough to cover a whole stem.
Starting at coordinate $t_0$, take the first point $y$ on this path
belonging to a site ball, say $B_K(a_j,z_j)$, and write $t=d(x,y)$.
Such a point exists because the endpoint of the path is a site.
The complementary-length bound gives
\begin{equation}\label{eq:6.6}
 t+O\le t_0+E-Z+O=2E-R+B_c\le1/2-2S-B_c.
\end{equation}
Points of $K$ projecting at or beyond $y$ are within
$D-t\le R-B_c$ of $y$, by maximality of the path.
The others are within $t+O\le1/2-B_c$.

For sites projecting at or beyond $y$, the leaf distances decrease
when $x$ moves to $y$. For all other sites,
\[
 d(y,l_i)-R+2b_i\le t+O+2S\le1/2-B_c<1,
\]
so any of the odd widths suffices. If $j=h$, retain the assignment.
Otherwise $a_h$ projects strictly before $y$. Indeed,
$d(x,l_h)\le R$ means that $x\in B_K(a_h,z_h)$. If $a_h$ projected
at or beyond $y$, this ball would also contain $y$, contradicting
the disjointness of the site balls. Make $j$ distinguished and give
its old width to $h$. Since $y\in B_K(a_j,z_j)$, the inequalities
in~\eqref{eq:6.4} still hold. Replace $x$ by $y$, and keep $h$ as
the index of the distinguished leaf after this possible exchange.

The ball of radius $R$ centred at $x$ now covers $K$, its direct
grafts and the distinguished private tree. For each $i\ne h$,
apply Lemma~\ref{lem:remainder} to $[x,a_i]\cup T_i$ rooted at $x$,
with deepest path $[x,l_i]$. If any points remain uncovered, their
hull has length at most $d(x,l_i)-R+2b_i\le c_i$. The ball assigned
to $l_i$ therefore suffices.
\end{proof}

\section{Covering from a nearly maximal set of distant points}\label{sec:7}

We now prove Proposition~\ref{th:5}. We have only $k-d$ marked points
to start with, and their separation may be slightly less than $2R$.
Thus a large ball may cover several marks. We shall exploit this
possibility to free some labels, while keeping track of the part of
the tree that lies between the terminal branches.

The difficulty is to use the smallest radii. We group some of the
branches in triples. On each triple a large ball covers one branch
and part of the other two, leaving two short pieces for small balls.
We choose the triples in Section~\ref{sec:7.4} and allocate the radii
in Sections~\ref{sec:7.5} and~\ref{sec:7.6}. For the remaining branches,
a traversal of the connecting tree will determine the order in which
we assign the radii.

\subsection{Two separation thresholds}\label{sec:7.1}

\begin{proof}[Proof of Proposition~\ref{th:5}]
Fix $k,d,T$ as in Proposition~\ref{th:5}, with $R=k-1/2$, and put
$\theta=10^{-12}$ and $\mu=4\cdot10^{-6}$.
Choose a finite $1$-net $X$ of $T$ containing the marked points and
all the leaves. For $j\ge0$, let $q_j$ be the maximal cardinality of a
subset of $X$ whose points are at mutual distances greater than $2(R-j)$.
Set $D_0=105d$ and let
\[
 M=\min\{j\ge0:q_j\ge k-D_0\},\qquad
 H=\min\{j\ge\max(1,M):q_{6000j}\ge k-j\}.
\]
Both minima are taken over integers and are at most $d$, since
$D_0\ge d$ and $q_d\ge k-d$. Put
\[
 R_*=R-M,\qquad r=q_{6000H},\qquad A=k+M-r.
\]
We have
\[
 0\le M\le H\le d,\qquad 1\le H\le\theta k,\qquad
 D_0\ge105H,\qquad R':=R-6000H>0.999k.
\]
Also $r\ge k-H$ and $M\le H$, so $A\le2H$.

Let us explain the choice of the two thresholds. The minimality of
$M$ will allow us to use each of the $M$ largest balls on at least two
of the $r$ points. If each covers a pair, the number of labels left
after reserving one for each remaining point is
\[
 (k-M)-(r-2M)=A.
\]
So far $A$ could be small or even negative. The second threshold will
control the length between the terminal branches and, when needed,
allow us to cover more points with the largest balls.

Put $n=1000H$ and $S=2n$. We shall set aside $n$ triples for
the smallest radii. The interval $[R_*-S,R_*]$ is chosen to leave
room for one large ball per triple and for the balls needed between
the branches.

\subsection{Restoring the separation}\label{sec:7.2}

Among the sets attaining $q_M$, choose $W_0$ with maximal hull
length. Similarly, among the sets attaining $q_{6000H}$, choose $W$
with maximal hull length and, subject to this, with $|W\cap W_0|$ as
large as possible. We shall increase the separation of the points of
$W$ to more than $2R_*$ by appending short segments at a small
number of them.

Apply Lemma~\ref{lem:sites} with $a=R_*$ to $W_0$. Denote the hull,
the hull of the sites, the length outside the hull and the sum of
the deficits by $F_0,K_0,B_0,Z_0$.
With
\[
\Delta_0=k^2-|W_0|R_*\le(D_0+M+1/2)k\le1.015D_0k,
\]
equation~\eqref{eq:6.1} gives $Z_0+B_0\le\Delta_0$ and
$\ell(K_0)+2B_0\le2\Delta_0$.

If a private tree of $W_0$ contains a single point of $W$, this
point is the original mark. Indeed, the paths from all the other
points enter the private tree through its site. By the height
property of Lemma~\ref{lem:sites}, replacing the point by the original
mark preserves separation and cannot decrease the hull length.
The assertion follows from the tie rule maximizing $|W\cap W_0|$.
If a private tree contains $j\ge2$ points of $W$, their hull has
length greater than $jR'$. At least
$jR'-R_*\ge jR'/2.01$ of this length lies outside $F_0$.
The tree $K_0$ with its direct grafts has length at most
$2\Delta_0-B_0$, so it contains at most
$1+(2\Delta_0-B_0)/R'$ points of $W$, by the traversal bound.
Finally, at most $Z_0/R_*$ members of $W_0$ are internal to $F_0$;
its other members are leaves of $T$ by Lemma~\ref{lem:sites}.

Append a segment of length $12000H$ at each point of $W\setminus W_0$
and at each point of $W\cap W_0$ which is not a leaf of $T$.
The number of appended segments is at most
\[
 1+\frac{2.01B_0+2\Delta_0-B_0+Z_0}{R'}
 \le1+\frac{3.01\Delta_0}{R'}<3.1D_0.
\]
Here we used $B_0+Z_0\le\Delta_0$, $R'>0.999k$ and $D_0\ge105$.
Their total length is less than $3.1D_0\cdot12000H<\mu Hk$, so
the enlarged tree $\widehat T$ satisfies
\[
 \ell(\widehat T)\le k^2+\mu Hk.
\]
Its $r$ resulting tips are leaves at mutual distances greater than
$2R_*$. A pair with neither tip extended already belonged to $W_0$;
every other pair has gained at least $12000H$ in distance.
Write $w_i$ for the points of $W$, $\lambda_i$ for the length
appended at $w_i$ (possibly zero) and $l_i$ for the resulting tip.
Apply the decomposition of Section~\ref{sec:6.1} with $a=R_*$
to the $l_i$ in $\widehat T$. We keep the notation $F,K,a_i,h_i,B$
and $T_i$ of that section and call $b_i=\ell(T_i)-h_i$ the
\emph{charge} of $i$.

\paragraph{Returning to the original marks.}
We shall use the separation of the $l_i$ in $\widehat T$ to construct
balls, but we need only cover $T$. In particular, we must distinguish
the private tree $T_i$ from its original part $T_i\cap T$.

The hull $F$ is obtained from the hull of $W$ by adjoining the new
segments. Since $\lambda_i<R_*$, all the sites belong to $T$. We claim
that the height of $T_i\cap T$ above $a_i$ is $h_i-\lambda_i$,
attained at $w_i$. If $w_i$ is internal to the hull of $W$, then
$a_i=w_i$ and $T_i$ consists of the added segment alone. Otherwise
$w_i$ is a leaf of $T$ by Lemma~\ref{lem:sites} at the original
separation $2(R-6000H)$. A graft of $T$ attached to the stem strictly
beyond $a_i$ is attached to the terminal part of the hull of $W$.
A leaf in this graft farther from $a_i$ than $w_i$ could replace
$w_i$ while preserving the original separation and increasing the
hull length. This proves the claim. In particular $T_i$ has height
$h_i$.

\paragraph{Length estimates.}

By the traversal bound $rR_*<\ell(\widehat T)$. Set
$\Delta=k^2+\mu Hk-rR_*$. We have
\[
 -10^{-5}H\le A\le2H,\qquad r\le k+2H,\qquad
 \Delta\le(A+1/2+5\cdot10^{-6}H)k.
\]
Indeed, if $e=-A$ is a positive integer, then
$eR_*<k/2+M(M+1/2)+\mu Hk$. Using $k/2\le ek/2$ and
$M\le H\le\theta k$ gives
$e/H<(\mu+2\theta)/(1/2-2\theta)<10^{-5}$.
The bound on $\Delta$ follows by expanding $r=k+M-A$:
\[
 \Delta=(A+1/2+\mu H)k+(M-A)(M+1/2)
 \le(A+1/2+5\cdot10^{-6}H)k.
\]
Thus, with $Z=\sum_i(R_*-h_i)$, we deduce from~\eqref{eq:6.1} that
\[
 Z+B\le\Delta,\qquad \ell(K)+2B\le2\Delta.
\]

\subsection{Covering the part between the private trees}\label{sec:7.3}

We shall find a small set $D$ of indices and associate with each
$i\in D$ a set of diameter at most $2(R_*-S)$, so that these sets
together with the $T_i\cap T$ for $i\notin D$ cover $T$. Thus we
can reserve one of the large radii for each $i\in D$. In the special
case $M=A=0$ and $H\le1000$ we will modify this choice in
Section~\ref{sec:7.5}.

Root $T$ at an arbitrary point. Repeatedly choose a deepest uncovered
point of $X$ and place a ball of radius $R-6000H$ with centre at
this distance towards the root, stopping at the root if necessary.
This covers every remaining point at distance at most twice the
radius from the chosen point. Indeed, for descendants of the centre
this follows by maximality of the depth, and otherwise the path
passes through the centre. Thus the chosen points are mutually
farther than $2(R-6000H)$ apart, so we use at most $r$ balls.
Since each ball contains at most one point of $W$, we use exactly
$r$ balls and may index them by the points of $W$ they contain.
Increasing their radii to $R_*-2S$ covers $T$, since
$6000H-M-2S>1$ and $X$ is a $1$-net.

Call $i$ \emph{oversized} if $\operatorname{diam}(T_i)>2(R_*-S)$.
Let $G'$ consist of $K$, the grafts of $T$ attached directly to $K$,
and the sets $T_i\cap T$ for oversized $i$. We include these last
sets because a single ball of radius $R_*-S$ might fail to cover
one of them. For each such $i$ we have $b_i>R_*-2S$, since
$\operatorname{diam}(T_i)\le h_i+b_i$. As $\sum_i b_i\le B$,
there are at most $B/(R_*-2S)$ oversized indices. Thus
\[
 \ell(G')\le\ell(K)+B+\frac{R_*B}{R_*-2S}
 \le\ell(K)+3B\le3\Delta,
\]
where we used $R_*>4S$, $\ell(K)+2B\le2\Delta$ and $B\le\Delta$.

We call the intersection of a ball with $G'$ its trace. We leave
centres in $G'$ fixed. Consider a centre outside $G'$, say in
$T_i\setminus G'$. If the point indexing its ball is different from
$w_i$, move the centre to $a_i$. If it is $w_i$, move the centre
onto $[a_i,w_i]$ at distance
\[
 \max\{0,h_i-\lambda_i-(R_*-2S)\}\le2S
\]
from $a_i$. This is at most the original distance to $a_i$ by the
triangle inequality. Thus each ball still covers the point indexing
it and no trace shrinks. The traces are now balls in $G'$ centred at the
projections of the new centres, with radii at least $R_*-4S>k/2$.

\paragraph{Reducing the number of balls on $G'$.}
We use the following observation. A finite cover of a finite metric
tree $J$ by balls with centres in $J$ and radii at least $\eta>0$
has a subcover of size at most $1+2\ell(J)/\eta$. Indeed, take an
inclusion-minimal subcover $B_J(c_i,r_i)$, $1\le i\le m$, and
choose $x_i$ covered only by the $i$th ball. Then
$d(c_i,x_i)\le r_i<d(c_i,x_j)$ for $j\ne i$.
Assign each point of $J$ to a nearest $x_i$ and take closures to
obtain cells $V_i$, breaking ties as in Section~\ref{sec:5.1}. These
cells are subtrees whose lengths sum to $\ell(J)$, and each $c_i$
lies strictly in its own cell. If $m\ge2$, each $V_i$ meets some
other $V_j$ at a point $z$ with $d(z,x_i)=d(z,x_j)$. Hence
\[
 r_i<d(c_i,x_j)
 \le d(c_i,z)+d(z,x_i)\le2\ell(V_i).
\]
Summing gives $m<2\ell(J)/\eta$ when $m\ge2$, proving the observation.
Applying this to the traces, whose radii are at least
$R_*-4S>k/2$, we may retain at most $1+4\ell(G')/k$ traces
covering $G'$.

Let $D$ consist of the indices of the retained traces and all
oversized indices. To $i\in D$ assign its retained trace, or the
empty set if its trace was discarded. For an oversized index this is
the whole assignment and its diameter is at most $2(R_*-2S)$.

If $i\in D$ is not oversized, we also assign to it $T_i\cap T$,
which by definition has diameter at most $2(R_*-S)$. If the
adjusted centre is outside $T_i$, then $w_i$ is a farthest
point of $T_i\cap T$ from it, so the ball covers all of $T_i\cap T$.
If the centre belongs to $T_i$, every point of the
trace lies within $R_*-2S$ of $a_i$, since $T_i$ meets $G'$
only at $a_i$. As $h_i\le R_*$, the cross distances are at most
$2(R_*-S)$, as desired. There are at most
$B/(R_*-2S)$ oversized indices, so
\[
 |D|\le1+\frac{4\ell(G')}{k}+\frac{B}{R_*-2S}
 \le1+\frac{14\Delta}{k}\le100H.
\]
For later use, consider a group of indices outside $D$. Suppose the
corresponding $w_i$ are at pairwise distances at most $2t$, where
$t\ge R_*-S$. Then a single ball of radius $t$ covers all the
corresponding $T_i\cap T$. Indeed, each $T_i$ has diameter at most
$2(R_*-S)$, and the distance between points in two different original
parts is at most the distance between their marks by the height
property of Section~\ref{sec:7.2}. Apply Lemma~\ref{lem:balls}.

\subsection{Selecting triples of tips}\label{sec:7.4}

To select triples we first incorporate the charges into the distances.
Form a tree $U$ by extending each tip $l_i$ of $F$ by $b_i$, with no
grafts, and denote the endpoint by $y_i$. Thus
\[
 d_U(y_i,y_j)=d_{\widehat T}(l_i,l_j)+b_i+b_j\quad(i\ne j),
 \qquad \ell(U)=\ell(F)+\sum_i b_i\le\ell(\widehat T).
\]
We use $U$ only to select triples and compare distances. The centres of
the balls will be chosen in $\widehat T$.

\paragraph{Selection of the triples.}
Consider parameters satisfying
\[
 1\le P\le2H,\qquad 0\le\beta\le3P,\qquad
 \alpha=P/5,\qquad \rho=R_*+\beta/2,
\]
and suppose that $\ell(U)-r\rho\le Pk/100$.
We claim that, even after excluding $D$ and up to $2H$ other indices,
we can find $n+H$ disjoint triples of tips of $U$, all of the same
type. The two types we allow are as follows.
\begin{itemize}
\item In a \emph{compact triple}, all three distances are at most
$2\rho+2\alpha$.
\item In a \emph{pair group}, two tips are within $2\rho$ of one
another and the third is within $2R_*+100P$ of both.
\end{itemize}
When $\beta=0$ the second type is impossible, since distances in $U$
between distinct tips exceed $2R_*$. We ask for $n+H$ triples so
that up to $H$ can be used in the initial allocation while leaving
$n$ for the smallest radii.

Choose disjoint pair groups greedily. If there are fewer than $n+H$,
discard their tips and choose disjoint compact triples greedily.
Suppose again that there are fewer than $n+H$. Let $f$ be the total
number of excluded tips, including the initial exclusions and the
tips in the chosen triples. Then
\[
 f\le100H+2H+6(n+H)<7000H.
\]
Among the remaining available tips there is neither a pair group nor
a compact triple. Take a maximal matching using pairs at distance
at most $2\rho$, and let $u$ be its size. The $v=r-f-2u$ unmatched
tips are at mutual distances greater than $2\rho$.

\paragraph{Isolated regions for the matched pairs.}
For a matched pair $p,q$, put $d_0=d(p,q)\le2\rho$. Any other
available tip $w$ has distance greater than $2R_*$ from both endpoints,
and greater than $2R_*+100P$ from at least one of them, since there
is no pair group. Projection onto $[p,q]$ gives
\[
 2d(w,[p,q])+d_0=d(w,p)+d(w,q)>4R_*+100P.
\]
As $d_0\le2R_*+3P$, we have
$d(w,[p,q])>R_*+48.5P$.
There are at least three available tips, since $r-f\ge k-7001H$.
We may therefore append to $[p,q]$ a segment of length $5P$ leaving
this path towards another available tip.
Every point of the resulting region is within $R_*+6.5P$ of an
endpoint of the pair and farther than $R_*+43.5P$ from every other
available tip. The regions are consequently disjoint. Each has
length greater than $2R_*+5P\ge2\rho+2P$.

For each of the $f$ excluded tips take a segment of length $R_*-7P$
towards another tip. These segments are mutually disjoint and avoid
the matched regions, since an intersection would put two distinct
tips at distance at most $2R_*$. Let $Q$ be the union of the segments
and the matched regions. Then
\[
 \ell(Q)\ge(2u+f)\rho+2Pu-9Pf.
\]
Every point of $Q$ is farther than $R_*+7P$ from every unmatched tip.

\paragraph{The subtree joining the unmatched tips.}
For each unmatched tip $y_i$, put
\[
 B_i=B_U(y_i,\rho),\qquad \delta_i=\ell(B_i)-\rho.
\]
The balls are disjoint, avoid $Q$, and have length at least $\rho$.
Thus, with
\[
 V=Pk/100+9Pf<Pk/90,
\]
where $1/100+9\cdot7000\theta<1/90$, we have
\begin{equation}\label{eq:7.1}
 \sum_i\delta_i+2Pu\le V.
\end{equation}

Follow the terminal stem from $y_i$ to its first branch point or to
distance $\rho$, whichever comes first. Denote the endpoint by $a'_i$,
the length by $h'_i$, and put $z'_i=\rho-h'_i$.
We have $z'_i\le\delta_i$. Indeed, if $h'_i<\rho$, at least two
forward directions at $a'_i$ reach distance $\rho$ from $y_i$.
Each leads to another tip of $U$, and all such tips lie farther
than $2R_*>\rho$ from $y_i$. Hence
$\ell(B_i)\ge h'_i+2(\rho-h'_i)=\rho+z'_i$.

Remove these disjoint pendant stems, retaining their endpoints $a'_i$.
The remainder is a connected subtree $K'\supseteq Q$, and
\[
 \ell(K'\setminus Q)
 \le V-2Pu+\sum_i z'_i\le2V.
\]
Moreover,
\[
 d(a'_i,Q)>R_*+7P-\rho\ge5.5P>\alpha
\]
whenever $Q$ is nonempty. Thus the balls
$\widetilde B_i=B_{K'}(a'_i,\alpha)$ avoid $Q$.
No point belongs to three of these balls: the corresponding sites
would be at pairwise distances at most $2\alpha$, and their tips
would form a compact triple since
$d(y_i,y_j)=h'_i+d(a'_i,a'_j)+h'_j\le2\rho+2\alpha$.
Consequently
\[
 \sum_i\ell(\widetilde B_i)\le2\ell(K'\setminus Q)\le4V.
\]
If $\ell(K')<\alpha$, the same argument gives $v\le2$.
Otherwise every $\widetilde B_i$ has length at least $\alpha$:
it either contains a path of that length or is all of $K'$.
Hence $v\le\max(2,4V/\alpha)<k/2$.
On the other hand, \eqref{eq:7.1}, $r\ge k-H$ and $f<7000H$
give $v=r-f-2u>(1-7001\theta-1/90)k>0.98k$,
a contradiction. This proves the selection.

\subsection{Allocating the largest radii}\label{sec:7.5}

Our first task is to use the $M+t$ largest balls, for some $t\ge0$,
on groups of two or three sets $T_i\cap T$. For indices outside $D$
and radii at least $R_*-S$, it suffices to check the distances between
the corresponding marks $w_i$ by Section~\ref{sec:7.3}. We also need
to leave $n$ disjoint triples of the same type for Section~\ref{sec:7.6}.

Whenever the first threshold is used below with $M>0$, reserve
$M$ disjoint pairs outside $D$ \emph{before} selecting any triples.
A maximal matching at distance at most $2(R-M+1)$ leaves at most
$q_{M-1}<k-D_0$ points unmatched, and hence has more than
\[
 (D_0-H-100H)/2\ge2H
\]
pairs. Each of the $M$ largest balls can cover any reserved pair.
Exclude the $2M\le2H$ reserved indices when applying
Section~\ref{sec:7.4}. If some pairs are not used, return their
members to the final assignment in Section~\ref{sec:7.7}.

After this allocation the largest remaining radius will be $R_*-t$.
Write $C$ for the number of remaining labels minus the number of
remaining sites. If $\nu$ of the $M+t$ balls each cover a triple and
the others each cover a pair, then
\[
 C=k-(M+t)-\big(r-2(M+t)-\nu\big)=A+t+\nu.
\]
Thus we can increase the number of spare labels in two ways. We
can use more than $M$ balls on pairs, or we can cover a triple in
place of a pair. The choice depends on the size of $A$ relative
to $H$.

\smallskip
\noindent\textbf{Case 1.} If $A\ge0.0007H$, take
$P=A$ and $\beta=2A+1-0.0002A$. The length hypothesis holds since
\[
 \frac{\ell(U)-r\rho}{Ak}
 \le\frac{(M-A)^2+0.0001Ar+\mu Hk}{Ak}
 \le\frac{4\theta+\mu}{0.0007}+0.0001(1+2\theta)<0.0062.
\]
Reserve the $M$ pairs, select the triples, and use the $M$ largest
balls on the reserved pairs. We have $t=0$ and $C=A$.

\smallskip
\noindent\textbf{Case 2.} Suppose $A<0.0007H$ and $H>1000$.
Put $b=\lfloor H/5\rfloor$, $P=A+b$ and $\beta=0$. Then
\[
 0.198H<P<0.201H,\qquad
 \ell(U)-r\rho\le\Delta\le0.001205Hk<0.0062Pk,
 \qquad |D|<0.049H.
\]
Thus the selection gives compact triples only.

If $H<2M$, reserve $M$ pairs and then select the triples.
Use the first $b$ large labels on $b$ of the compact triples.
Their marks are at mutual distances at most $2R_*+0.4P$, while the last of these
radii is $R_*+M-b+1$ and $M-b>0.3H>0.2P$.
Use the next $M-b$ labels on reserved pairs, returning the unused
reservations to the final assignment. This leaves $t=0$, $C=A+b$.

If $H\ge2M$, use instead the minimality of $H$, giving
$q_{6000(H-1)}\le k-H$. On members outside $D$ a maximal
matching at distance at most $2(R-6000(H-1))$ has size at least
\[
(H+M-A-|D|)/2>M+b .
\]
Indeed, $M\le H/2$ and
$(1-0.5-0.0007-0.049)/2>0.2$.
Use only this second matching: reserve $M+b$ pairs before selecting
the triples and exclude their indices. This is allowed since
$2(M+b)\le1.4H\le2H$.
The $M+b$ largest balls cover the corresponding pairs, since
$6000(H-1)\ge M+b$. We have $t=b$, $C=A+b$.

\smallskip
\noindent\textbf{Case 3.} Suppose $A<0.0007H$ and $H\le1000$.
Since $-10^{-5}H\le A<0.0007H$ and $A$ is an integer, $A=0$.
Choose $P=\beta=1$. Then $\rho=k-M$ and
\[
 \ell(U)-r\rho\le M^2+\mu Hk
 \le1000(\theta+\mu)k<0.0062k,
 \qquad\Delta\le0.505k.
\]

Suppose first that $M\ge1$. Reserve $M$ pairs before selecting
the triples. For pair groups, use all $M$ reserved pairs, giving
$t=C=0$. For compact triples, use the ball of radius $R$ on one
triple, since $2R_*+1.4\le2R$, and the next $M-1$ balls on
reserved pairs. Return the last reservation to the final assignment.
This gives $t=0$, $C=1$.

Suppose now that $M=0$, so that $r=k$.
No $w_i$ is internal to the hull of $W$, for otherwise
$h_i\le12000H$ and $R-h_i\ge R-12000H>\Delta$, contradicting
$Z\le\Delta$. Hence the $w_i$
are leaves of $T$ by maximality of the hull. If their mutual
distances exceed $2R$, Lemma~\ref{th:9} applies directly.

Otherwise choose $w_i,w_j$ at distance at most $2R$.
Even the enlarged private trees have diameters at most
$R+B\le R+\Delta<2(R-S)$, so $(T_i\cup T_j)\cap T$ has diameter
at most $2R$. Writing $z_v=R-h_v$, we have
\[
 d(a_i,a_j)=d(w_i,w_j)-(h_i-\lambda_i)-(h_j-\lambda_j)
 \le z_i+z_j+24000H.
\]
We wish to use radius $R$ for this pair. Since either index may
belong to $D$, we must modify the covering of Section~\ref{sec:7.3}.

For $x\in K$, let $u$ be its distance to the nearest site.
Since every leaf of $K$ is a site, $B_K(x,u)$ contains two segments
of length $u$ in distinct directions, unless $u=0$.
At each site $a_v$ with $z_v>0$, Lemma~\ref{lem:sites} supplies
a segment of length $z_v$ in $K$, directed away from $x$ and lying
in $B_K(a_v,z_v)$. These site balls are disjoint, and the segments
lie outside $B_K(x,u)$ up to their endpoints. Hence
\[
 2u+Z\le\ell(K)\le\Delta-B+Z,
 \qquad u\le(\Delta-B)/2.
\]
Every point of $K$ and of its directly attached grafts in $T$ is
therefore within $L_0=(\Delta+B)/2$ of a site.

Assign these points to nearest sites. We claim that the ball of
radius $R$ can cover the points assigned to $i,j$ together with
$(T_i\cup T_j)\cap T$. The assigned points lie in a tree of length
at most $\ell(K)+B\le2\Delta<2R$. From a point assigned to $i$ the
distance to any point of $T_i\cap T$ is at most $L_0+R$, and the
distance to any point of $T_j\cap T$ is at most
\[
L_0+z_i+z_j+24000H+R-z_j\le R+1.5\Delta+24000H<2R,
\]
using $z_i\le\Delta-B$. Interchanging $i$ and $j$ gives the same
bound. Lemma~\ref{lem:balls} proves the claim.

We now replace $D$ by a maximal set of the remaining sites at mutual
distances greater than $k/4$. There are at most
$1+8\ell(K)/k\le1+16(0.505)<10$ of them by the traversal bound. Assign each remaining site to a
representative in $D$ within $k/4$. A representative $a_v$ receives
$T_v\cap T$ and the points of $K$ and its direct grafts assigned to
all sites it represents. These latter points are within
$L_0+k/4<R-2S$ of $a_v$. The whole set thus has diameter at most
$2(R-S)$. Exclude $D$ and the two indices $i,j$ when applying
Section~\ref{sec:7.4} with $P=\beta=1$. This is allowed since
$2\le2H$. We obtain $t=C=1$.

In each case requiring further work the initial groups avoid $D$ and
leave at least $n$ disjoint triples of one type. We retain exactly $n$
of them. Table~\ref{tab:allocation} gives the parameters to be used
below. In particular $0\le C\le2H$ and $0\le t\le H$.

\begin{table}[htbp]
\centering
\caption{Parameters for the retained triples. In Cases 2 and 3 we
have $A<0.0007H$. In Case 2, $H>1000$ and $b=\lfloor H/5\rfloor$.
In Case 3, $H\le1000$ and $A=0$.}%
\label{tab:allocation}
\smallskip
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}llcccc@{}}
\toprule
Case & Condition & $P$ & $\beta$ & $t$ & $C$\\
\midrule
1 & $A\ge0.0007H$ & $A$ & $2A+1-0.0002A$ & $0$ & $A$\\
2 & $H<2M$ & $A+b$ & $0$ & $0$ & $A+b$\\
2 & $H\ge 2M$ & $A+b$ & $0$ & $b$ & $A+b$\\
3 & $M>0$, pair groups & $1$ & $1$ & $0$ & $0$\\
3 & $M>0$, compact triples & $1$ & $1$ & $0$ & $1$\\
3 & $M=0$, a pair at distance at most $2R$ & $1$ & $1$ & $1$ & $1$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Covering the retained triples}\label{sec:7.6}

Number the retained triples from $0$ to $n-1$. For triple $j$ we
use one large ball of radius $R_*-s$, where $s=t+j$, and two small
balls, one on each of two branches. On some branches we shall also
use a spare label. By an \emph{effective width} $w$ we mean
that the small ball, together with its extra ball if there is one,
can cover any remaining subtree of length at most $w$. Without a
spare label we take $w$ to be the width of the small ball.

\paragraph{A criterion for a single triple.}
Let $h$ be the index of the branch receiving no small ball, and put
\[
 p_h=b_h-s,\qquad p_i=w_i-b_i-s\quad(i\ne h),
\]
where $w_i$ is the effective width assigned to branch $i$.
It suffices to check
\begin{equation}\label{eq:triple}
 d_U(y_i,y_{i'})\le2R_*+p_i+p_{i'}\qquad(i\ne i').
\end{equation}
After subtracting the charges, these are the pairwise
intersection inequalities for the balls centred at the $l_i$ with
radii $r_h=R_*-s$ and $r_i=R_*-s+w_i-2b_i$ for $i\ne h$.
The pair involving $h$ gives $r_i>R_*+s$, since
$d_F(l_h,l_i)>2R_*$, so all these radii are positive.
Choose a common point $x$ in the hull of the three tips by
Lemma~\ref{lem:balls}.

Every other stem is disjoint from $B(l_h,R_*)$, because
$d(l_h,a_i)=d(l_h,l_i)-h_i>R_*$. Thus $x$ lies on the subtree
joining the three sites or on the distinguished stem. In the first
case the height bound shows that the large ball covers $T_h$.
In the second, move $x$ towards $a_h$ to depth
$c=(h_h-R_*+s)_+\le s$, preserving all three constraints. Points whose
projections on the stem lie ahead of $x$ are within $h_h-c\le R_*-s$;
the others are within $c+b_h\le s+b_h<R_*-s$. Here $b_h<100P$ for
either type of triple and $2s+100P<2202H<R_*$.

For $i\ne h$, the point $x$ is outside its stem. Apply
Lemma~\ref{lem:remainder} to $[x,a_i]\cup T_i$, rooted at $x$,
with $p=R_*-s$. The hull of its uncovered part, if nonempty, has
length at most $d(x,l_i)-(R_*-s)+2b_i\le w_i$.
This proves the criterion.

\paragraph{Pair groups.}
By Cases 1 and 3 of Table~\ref{tab:allocation}, $\beta\le2(C-t)+1$.
Of the two close tips, give a small ball only to the one with smaller
charge, breaking ties arbitrarily. Give it label $C+j$ and give the
third tip label $C+n+j$. For the close pair we have
$p_i+p_{i'}\ge 2(C+j)+1-2s=2(C-t)+1$. For either of the other
pairs this sum is at least $2(C-t)+2n+1-200P>100P$.
Thus~\eqref{eq:triple} holds even when $C=0$.

\paragraph{Compact triples.}
Put $L=\beta+0.4P$, so the three distances in $U$ are at most
$2R_*+L$. The sum of any two charges is less than $L$, by separation
in $F$. Give the two small balls to the two tips of smallest charge.
To check~\eqref{eq:triple} it suffices that both effective widths
be at least $2s+L$. Indeed $p_i+p_{i'}\ge L$ for a pair involving
the largest charge, and for the other pair the sum is greater than
$2(2s+L)-2s-L\ge L$.

Give the two small balls of triple $j$ labels $C+2j,C+2j+1$.
For $0\le i<2n$ the ball of label $C+i$ has width
$\omega_i=2(C+i)+1$ and belongs to the triple with
$s=t+\lfloor i/2\rfloor$. Writing $\gamma=2(C-t)+1$, we have
\[
 \omega_i-2s=\gamma+i+(i\bmod2)\ge\gamma+i.
\]
In all compact cases $C\ge1$ and $L<\gamma+C/2$.
For Case 1, $L-\gamma=0.3998C$. For Case 2, use $L=0.4C$,
$C-t\ge-10^{-5}H$ and $C>0.198H$. In Case 3, we have
$L=1.4$, $C=1$ and $t\le1$.

Only the first $m=\lceil C/2\rceil$ small balls can therefore
fall short of the required width. Increase each of their effective
widths by $C/2$ using the $m$ largest labels below $C$, one for
each increase. The smallest of these extra widths is
$2\lfloor C/2\rfloor+1\ge C$. We now have $w-2s\ge\gamma+C/2>L$
for every small ball.

\paragraph{Justification of the increase in width.}
A finite metric tree of length $l\le w+z$, with $w\ge2z>0$, can be
covered by two balls of widths $w,z$. This is clear if $l=0$.
Otherwise apply Lemma~\ref{lem:split} with $\lambda=l$, splitting
at any interior point of an edge. It gives $A,B\ge0$ with
$3A+B=l$, $A+B\le l/2$, and a cover by balls of radii $A+t,B-t$
for every $0\le t\le B$. Since $A\le l/3\le w/2$, the choice
$t=\max(0,B-z/2)$ makes the radii at most $w/2,z/2$, respectively.

Apply this with $w=\omega_i$ and $z=C/2$. We have
$\omega_i\ge2C+1\ge2z$, and the remaining hull has length at most
$\omega_i+C/2$. The ball of label $C+i$ and its extra ball of width
at least $C$ therefore cover the hull.

\subsection{The remaining sites}\label{sec:7.7}

We set aside any unused labels below $C$. The triples have thus
accounted for $3n+C$ labels and $3n$ sites. By the definition of $C$,
there is exactly one label left for each remaining site. More precisely,
the available indices are
\[
 C+2n,\ldots,k-1-M-t-n .
\]
Indeed, the initial groups used the $M+t$ largest labels. The triples
used the next $n$ largest labels and all $2n$ indices starting at $C$
in either allocation. These ranges are disjoint since $n=1000H$ and
$H\le10^{-12}k$.
Write $I$ for the set of remaining sites outside $D$. We have
\[
 |I|=k-M-t-3n-C-|D|\ge k-3104H>0.99k .
\]
Our aim is to divide $I$ into a small number of groups. In each
group, one large ball will cover the private tree of a distinguished
site and an initial part of the path to every other tip. We order
the sites so as to control the widths needed to finish the cover.

\paragraph{Ordering the sites.}
Append a segment of length $2b_i$ at each site $a_i$ of $I$ in $K$.
The resulting tree has length at most $\ell(K)+2B\le2\Delta$.
Traverse each edge twice and divide the walk into at most
$\lceil8\Delta/k\rceil\le21H$ intervals of length at most $k/2$.
Choose one visit to each appended endpoint and group the sites
according to the interval containing this visit.

In each nonempty group of size $v$ we can order the indices
$i_1,\ldots,i_v$ so that, with $h=i_1$,
\[
 d(a_h,a_{i_j})+2b_h+2b_{i_j}\le(j-1)k/v,\qquad 2\le j\le v .
\]
We call $a_h$ the \emph{leader} of the group.

To obtain this ordering, retrace the traversal interval to close a walk of
length at most $k$. Subtract $k/v$ from each of the $v$ cyclic
gaps between the chosen visits. The resulting sum is nonpositive.
Start at the visit ending a maximal partial sum, allowing the empty
sum. Every partial sum in the rotated order is then nonpositive,
including those that wrap around. Hence the distance along the
walk to visit $j$ is at most $(j-1)k/v$. The left-hand side is the
distance between the corresponding appended endpoints.

\paragraph{Covering each group.}
Assign one large ball to each leader and to each index in $D$, using
the next consecutive radii $R_*-s$. The offsets $s$ start at $t+n$
and are strictly less than $t+n+100H+21H<1.52n<S$. For indices in
$D$ the individual diameter bounds suffice. For a leader $a_h$ we
can cover
\[
 T_h\cup B_{\widehat T}(a_h,R_*-2s)
\]
with its assigned ball. Indeed $\operatorname{diam}(T_h)\le2(R_*-S)$
and the distance between a point of $T_h$ and a point of the second
set is at most $R_*+(R_*-2s)=2(R_*-s)$ since $T_h$ has height at
most $R_*$.

For another site $a_j$ of this group, consider $[a_h,a_j]\cup T_j$
rooted at $a_h$. Its deepest path $[a_h,l_j]$ has length
$d(a_h,a_j)+h_j$, and the length off this path is $b_j$.
By~\eqref{eq:6.2} with $p=R_*-2s$, the hull of the uncovered part
of $T_j$, if nonempty, has length at most
\[
 d(a_h,a_j)+h_j-p+2b_j\le d(a_h,a_j)+2b_j+2s.
\]

\paragraph{Assigning the last labels.}
Write $N=|I|>0.99k$ and let $g\le21H$ be the number of groups.
List the costs $d(a_h,a_j)+2b_j$ of all sites other than the leaders
in increasing order as $\xi_1,\ldots,\xi_{N-g}$. For $0\le u<k$,
the ordering within a group of size $v$ gives at least
$\lfloor vu/k\rfloor$ costs at most $u$.
Summing and taking $u=k(j+g-1)/N<k$ gives
\[
 \xi_j\le\frac{k(j+g-1)}N,\qquad 1\le j\le N-g,
\]
since the sum of the $g$ floors is at least
$\lfloor Nu/k\rfloor-g+1=j$.

\begin{samepage}
Assign label $C+2n+j-1$ to the $j$th cost. Since $2s<3.04n$,
$n=1000H$, and $g\le21H$, its required width satisfies
\[
 \xi_j+2s
 <2(j+g-1)+3.04n
 <2(C+2n+j-1)+1.
\]
Thus all the remaining labels suffice. Projecting the centres from
$\widehat T$ onto $T$ can only decrease
their distances to points of $T$. We obtain the desired cover of $T$,
which completes the proof of Proposition~\ref{th:5}.
\end{samepage}
\end{proof}

\section{An explicit bound for the covering theorem}\label{app:explicit}

We prove Theorem~\ref{th:2} for every $k\ge10^{87}$ using one
price shared by all the pieces of a finite tree. If even one piece
of small mass deficit has a sufficiently long central arc, the price
forces \emph{all} such pieces to lie close to their diameters.
Otherwise we find many distant points by counting the mass far
from the centre of each piece.

\subsection{The common price at a fixed mesh}

\begin{proof}[Proof of Theorem~\ref{th:2}]
It suffices to prove the result for finite metric trees. Indeed, the
finite intersection argument in Section~\ref{sec:1.3} passes from
finite trees to compact real trees for each fixed $k$.

Suppose that a finite metric tree of length at most $k^2$ admits no
such cover. As in Section~\ref{sec:4.1}, divide its distances by $k$,
so its length is at most $k$ and the available radii are
$(j+1/2)/k$ for $0\le j<k$. Put
\[
 B=10^{15},\qquad z=10^{-52},\qquad r=1-6z.
\]
If the length is less than $B$, the packing estimate in
Section~\ref{sec:4.1} gives a cover by at most $4B$ balls of radius
$1/2$, and there are more than $4B$ available radii at least this
large. Otherwise decompose the tree as there into at most $k/B$
pieces $P$ of lengths $l_P\in[B,3B]$.

Choose a finite $z$-net of demands on each piece and use the
columns of Section~\ref{sec:4.2}, retaining every possible ball trace
at each radius $s_i=iz$,
$1\le i\le b=r/z=10^{52}-6$. Give each radius a budget
of $(1-z)kz$ shared by all the pieces.

If a fractional cover within these budgets exists, local integrality
gives a distribution on covers of the demands of each piece. The sum
$W_i$ of the expected numbers of balls of radius at least $s_i$ is
at most $k(r-s_i+z)$. Apply Lemma~\ref{lem:tail-rounding} with
$L_*=3B$. Then $h=51$ since
$3B/2^{51}\le2r<3B/2^{50}$. Take $Q=2\cdot10^{33}$.
The error in each count is at most
\[
 52Q+\frac{36B+110r}{zQ}
 <3\cdot10^{35}<4zk-1 .
\]
Thus we can choose covers with fewer than $k(1-s_i-z)-1$ balls
of radius at least $s_i$, simultaneously for every $i$. Increasing
each radius by $z$ covers the entire piece. Since at least
$k(1-s_i-z)-1$ labels satisfy $j/k\ge s_i+z$, matching in decreasing
order gives a cover, a contradiction.

We can now apply Lemma~\ref{lem:common-price} with $K=k$.
It gives atomic measures on the pieces of total mass greater than
$(1-z)k$ with common maximum ball mass $M_k$ satisfying
$\int_0^r M_k(s)\,ds\le1$. On each piece divide distances by $r$
and multiply masses by $r$. The rescaled measures $\sigma_P$
have a common price $M(s)=rM_k(rs)$ for $0<s<1$, with
$\int_0^1 M(s)\,ds\le1$. Write $L_P=l_P/r$ for the rescaled length
and $m_P=\sigma_P(P)$. By Lemma~\ref{th:6} the \emph{deficit}
$L_P-m_P$ is nonnegative. Hence
\begin{equation}\label{eq:total-deficit}
 \begin{aligned}
 \sum_P(L_P-m_P)&\le \bigl(1/r-r(1-z)\bigr)k\le14zk,\\
 \sum_P l_P&\ge r^2(1-z)k\ge (1-13z)k .
 \end{aligned}
\end{equation}

\subsection{Refining pieces with a large deficit}

For this proof call a piece \emph{typical} if its deficit is at most
$\delta=10^{-35}$. The atypical pieces have total length
before rescaling at most
\[
 4B\cdot14zk/\delta=(14/25)k<2k/3,
\]
since $L_P\le4B$. By~\eqref{eq:total-deficit} there is at least one
typical piece of rescaled length at least $B$. We retain it throughout.

Whenever an atypical piece has rescaled length greater than $24$,
choose a point minimizing the integral of distance against arc length.
As in Appendix~\ref{app:rounding}, every direction there has at most
half the length of the piece.
Group the directions into two parts, each with between one third and
two thirds of the length. Take a single direction of length at least
one third if possible, and otherwise add directions until first
reaching one third. Include the cut point in both subtrees.

Restrict the measure to each subtree. The price $M$ still applies.
Both lengths exceed eight, so both deficits are nonnegative by
Lemma~\ref{th:6}. Their sum is the parent deficit minus the mass
of the cut point. In particular~\eqref{eq:total-deficit} holds
throughout the refinement.

Put $h_1=2\cdot10^{-15}$ and $\alpha=14z/\delta=(7/100)h_1$.
At any depth there are at most $\alpha k$ cuts, and
$4B(2/3)^{87}<24$. The number $m'$ of final pieces satisfies
\[
 \frac{m'}k\le\frac1B+87\alpha=\frac{659}{100}h_1<7h_1.
\]
The final pieces can again be assembled by successive gluings at
single points, by first undoing the binary cuts and then the original
decomposition.

To bound the length of the atypical pieces we count them just once,
in the final partition. At most $\alpha k$ of them remain, each of
rescaled length at most $24$. Consequently
\begin{equation}\label{eq:bad-length}
 \sum_{P\ \mathrm{atypical}}l_P
 \le24\alpha k=\frac{42}{25}h_1k<2h_1k.
\end{equation}

\subsection{A long central arc forces few leaves}

Work in rescaled distances on each typical piece $P$. Its
\emph{length core} $C$ consists of points at which every direction
has length at most $L_P-2$ (Appendix~\ref{app:price}). We first show
that every such core has diameter less than $h_0=10^{-7}$.

Otherwise Lemma~\ref{lem:price-long} gives
$M(s)\le2s+a$ for $0<s\le1/2$, where $a=10^{-6}$. Suppose that
some point in any typical piece has three directions of height at
least $0.0009$. Write $V(u)$ for the length of the closed ball of
radius $u$ about this point and set $g(u)=V(u)-2u$. Then
$g(u)\ge u$ on $[0.0001,0.0009]$. Except at the finitely many
distances to vertices, the number of components outside the ball is
$V'(u)$, since each outgoing edge contributes unit growth.

Each such component has mass at most its length $l$ plus $4a$.
For $l<1$ use the ball of radius $l/2$ about the midpoint of a
diameter of its closure. For $1\le l<2$, apply Lemma~\ref{th:6}
to the closure at radius $1/2$, using
$\int_0^{1/2}M(s)\,ds\le 1/4+a/2$. For $l\ge2$ apply it at radius one.
The central ball has mass at most $2u+a$, so typicality gives
\[
 g\le\delta+a+4aV',\qquad
 g'\ge \frac{g-\delta-9a}{4a}\ge\frac{g}{5a},
\]
where the last inequality uses $g\ge0.0001>5\delta+45a$.
Integration on the successive linear pieces yields
$g(0.0009)\ge0.0001\exp(160)>4B$, a contradiction.

Every typical piece therefore lies within $0.0009$ of any chosen
diameter. Indeed, projecting a more distant point onto the diameter
would give three directions of at least that height. This distance
bound also holds before rescaling by $1/r$.

Return to the tree with distances divided by $k$ and trim at height
$1/1024>0.0009$. Lemma~\ref{lem:trimmed-core} and
\eqref{eq:bad-length} bound the number of core leaves by
\[
 2m'+1024\cdot2h_1k<10^{-8}k.
\]
Restoring the original distances, Proposition~\ref{th:4} gives a cover, a
contradiction. This proves the claimed bound on the core diameters.

\subsection{Short cores give many distant points}

Apply Lemma~\ref{lem:price-short} at $h=h_0$ to the retained
typical piece of length at least $B$. It gives
$\int_0^1(1-M(s))_+\,ds\le24\cdot4h_0<0.01$.
By monotonicity $M(0.1)>0.9$. Lemma~\ref{lem:price-long} now
forces the length core of \emph{every} typical piece to have diameter
less than $h_1$. Apply Lemma~\ref{lem:price-short} again to the
retained piece, this time with $h=h_1$. Put $\tau=4h_1$ and
$c=100\tau$. Since $\int_0^1M(s)\,ds\le1$, the positive part of
$M-1$ also has integral at most $24\tau$. Monotonicity gives
\[
 M(s)\le1+\frac{24\tau}{1-s}\qquad(0<s<1).
\]

Fix a typical piece of rescaled length $L$. In each component of the
complement of its length core take the set $Y$ of points at distance
at least $1-\tau$ from the core. The part of the piece outside all
these sets has mass at most two by Lemma~\ref{lem:price-short}.
For each nonempty $Y$, write $2J$ for its diameter and $l$ for the
length of its component. We have $1+J-\tau\le l\le2$. Indeed, the
hull of two diameter endpoints and the attachment to the core has
length at least $1+J-\tau$, and the upper bound follows from
Lemma~\ref{lem:length-core}. Take one mark from $Y$ if $J\le1-c$, and both diameter
endpoints otherwise. All marks are at mutual distances at least
$2-2c$, since different components give distances at least $2-2\tau$.

Write $n_Y\in\{1,2\}$ for the number of marks from $Y$, let $U$
be its component and put $v_Y=\sigma_P(U\setminus Y)$. We claim
\[
 \sigma_P(Y)\le(1+50\tau)n_Y+v_Y.
\]
For $n_Y=2$ this follows from the component mass bound
$2+\delta\le2(1+50\tau)$. Otherwise $1-J\ge c=100\tau$.
Pricing a diameter ball, and taking a limit when $J=0$, gives
\[
 2\sigma_P(Y)\le2+\frac{48\tau}{1-J}
 \le2+48\tau+J\le1+50\tau+\sigma_P(U).
\]
The middle inequality uses $1-J\ge48\tau$; the last uses
$\sigma_P(U)\ge l-\delta\ge1+J-\tau-\delta$ and $\delta\le\tau$.
This proves the claim.

The mass $O$ outside all the deep sets, including the core and any
component with an empty deep set, is at most two. Summing the claim
and using $\sum_Yv_Y\le O$ gives, for the total number $N$ of marks,
\[
 L-\delta\le\sigma_P(P)\le(1+50\tau)N+2O
 \le(1+50\tau)N+4,
 \qquad N\ge(1-50\tau)L-5.
\]

Multiply distances by $r$ to return to the tree with distances
divided by $k$. The separation within each piece is at least
$s=r(2-2c)>2-900h_1$.

Two $s$-separated sets in subtrees meeting only at a point $p$ can
be merged after deleting at most one point. Indeed, let
$\alpha\le\beta$ be their nearest distances from $p$. If
$\alpha+\beta<s$, delete the point at distance $\alpha$.
Every other point on that side is at distance at least $s-\alpha$
from $p$, so every remaining cross distance is at least $s$.
The assertion is immediate if either set is empty.

Give atypical pieces empty sets and merge in the reconstruction
order. At most $m'-1$ marks are lost. By $L_P\ge l_P$,
\eqref{eq:total-deficit} and~\eqref{eq:bad-length}, their number
is at least
\[
 (1-50\tau)(1-13z-2h_1)k-6m'>(1-250h_1)k.
\]
Take $d=\lfloor k/10^{12}\rfloor$. Since
$d/k\ge10^{-12}-1/k>450h_1$, we have at least $k-d$ marks.
Their mutual distances in the original tree exceed
$(2-900h_1)k>2(k-1/2-d)$. Proposition~\ref{th:5}
gives the desired cover, the final contradiction.
\end{proof}

\clearpage
\appendix
\section{Simultaneous rounding of radius counts}\label{app:rounding}

We round distributions on local covers while controlling every
radius count. An extreme-point argument leaves at most $Q$ pieces
undecided. At each subsequent step we spend one extra ball on each
of these pieces and halve their lengths, keeping the same bound $Q$
on the number of undecided pieces.

\begin{lemma}\label{lem:tail-rounding}
Let $b$ be a positive integer and $z>0$. Put $s_i=iz$ for $1\le i\le b$
and $r=bz$. Fix $L_*>2r$ and consider a finite list of finite metric
trees of lengths at most $L_*$, each with a finite set of demands.
On each tree suppose we are given a probability distribution on
a finite list of covers of its demands by finitely many balls with
centres in that tree and radii among the $s_i$.
Write $W_i$ for the sum over the trees of the expected
numbers of balls of radius at least $s_i$.

Let $h$ be the least integer with $L_*/2^h\le2r$. For every positive
integer $Q$, there are covers of the demands with the same allowed
radii, possibly with new centres in the respective trees, such that
the total numbers $N_i$ of balls of radius at least $s_i$ satisfy
\[
 N_i\le W_i+(h+1)Q+
 \frac{12L_*+(2h+8)r}{zQ}\qquad(1\le i\le b).
\]
\end{lemma}

The local integrality argument in Section~\ref{sec:4.2} gives such
distributions from a fractional cover. In that case $W_i$ is at most
the total weight of the columns of radius at least $s_i$.

\begin{proof}
Normalize every cover on a piece of length $l$ to have sum of radii
at most $l+r$, without increasing any tail count. For a point, keep
at most one ball. Otherwise, if the sum is at least $l$, retain balls
until their radii first sum to at least $l$. Recenter this sublist
along a closed traversal of length $2l$, giving a radius-$s$ ball
the next $2s$ units (or what remains) and placing its centre at the
midpoint in time. It covers the whole piece and has total radius
less than $l+r$.

\paragraph{Selecting constraints and fixing choices.}
Let $t_i$ be a nonincreasing sequence of expected tail counts. Retain
index $1$, then the first later index where $t_i$ has dropped by more
than $\varepsilon$, and repeat. If $m+1$ indices were retained,
monotonicity would give
$\sum_i t_i>\varepsilon m(m+1)/2$. Thus at most $m$ are retained
whenever the opposite weak inequality holds. A nonincreasing sequence
bounded by $t_i$ at these indices is bounded by $t_i+\varepsilon$
everywhere.

Requiring the expected counts not to increase at at most $m$ retained
indices, take an extreme point of the probabilities on the cover lists.
With $p$ pieces at most $p+m$ probabilities are positive: otherwise
a nonzero perturbation preserves the $p$ probability sums and all
retained counts. Hence at most $m$ pieces use more than one cover.
Fix the other choices and set them aside.

\paragraph{Reducing to $Q$ pieces.}
If at most $2m$ pieces of length at most $L_*$ remain, normalization
gives $z\sum_i t_i\le2m(L_*+r)$. The preceding argument with
$\varepsilon=4(L_*+r)/(zm)$ leaves at most $m$ pieces and increases
every tail count by at most $\varepsilon$.
Choose $J\ge0$ so that initially there are at most $2^{J+1}Q$ pieces,
and apply this step with $m=2^JQ,2^{J-1}Q,\ldots,Q$.
It leaves at most $Q$ pieces, at total error less than
$8(L_*+r)/(zQ)$.

\paragraph{Halving the lengths.}
At step $j$, the at most $Q$ remaining pieces have length at most
$L_j=L_*/2^j$. Normalize again, so
$z\sum_i t_i\le Q(L_j+r)$, and retain at most $Q$ indices using
$\varepsilon_j=2(L_j+r)/(zQ)$.
On each piece place an extra radius-$r$ ball. It covers any piece
of length at most $2r$. Otherwise centre it at a point $v$ where
every direction has at most half the length; such a point minimizes
the integral of distance against arc length, whose derivative into
a direction of length $a$ is $l-2a$.
Delete the covered demands and split into the closed directions at $v$.
Assign each old ball to the child containing its centre, breaking ties
arbitrarily. Every remaining demand is covered in its own child,
since a ball from another child has radius at most $r$ and cannot
reach a point at distance greater than $r$ from $v$.

Normalize the child covers and apply the extreme-point argument at
the retained indices. At most $Q$ children remain undecided, each of
length at most $L_j/2$. Excluding the extra balls, the counts fixed
during this step plus the remaining expected counts do not increase
at retained indices, so the error at every index is at most
$\varepsilon_j$.

After $h$ steps finish each remaining piece with one radius-$r$ ball.
At most $(h+1)Q$ extra balls have been used. Errors add, since earlier
fixed choices are set aside, and
\[
 8(L_*+r)+2\sum_{j=0}^{h-1}(L_*/2^j+r)
 \le12L_*+(2h+8)r.
\]
Dividing by $zQ$ and adding the extra balls proves the lemma.
\end{proof}

\section{Quantitative bounds on a common price}\label{app:price}

In this section $T$ is a finite metric tree of length $L$, and $M$
is a price for a measure $\sigma$ on $T$ in the sense of
Section~\ref{sec:3}. Put $F(u)=\int_0^u M(s)\,ds$. We assume
\[
 8<L\le4\cdot10^{15},\qquad F(1)\le1,\qquad
 \sigma(T)\ge L-\delta,\qquad \delta=10^{-35}.
\]
We will apply the estimates to many trees with the same $M$. A long
arc in the central part of just one tree will give an upper bound
on the price for all of them. A tree with a short central part and
large total length will give a lower bound.

By Lemma~\ref{th:6}, every closed subtree of length at least two
has mass at most its length. Applying the lemma to $T$ and using
$(1-u)M(u)\le F(1)-F(u)$ gives
\begin{equation}\label{eq:price-upper}
 F(u)\ge(1-\delta/L)u^2,\qquad
 M(u)\le1+u+\frac{\delta}{L(1-u)}\qquad(0<u<1).
\end{equation}
We use the \emph{length core}
\[
 C=\{v\in T:\text{every direction at }v\text{ has length at most }L-2\}.
\]
The length of a direction is the sum of its edge lengths. The trimmed
core $C_a(T)$ of Section~\ref{sec:1.3} uses heights.

\begin{lemma}\label{lem:length-core}
The length core is a nonempty closed subtree. Each component of
$T\setminus C$ has length at most two. Every open direction $U$ at
a point of $C$, in particular any such component, satisfies
\[
 \ell(U)-\delta\le\sigma(U)\le\ell(U)+\delta .
\]
\end{lemma}
\begin{proof}
Minimize the integral of distance to a point against arc length.
At a minimum the derivative into a direction of length $a$ is
$L-2a\ge0$, so the point belongs to $C$. A direction longer than
$L-2$ persists at nearby points, proving closedness. At an interior
point of a path between two points of $C$ each direction is contained
in a direction at one of the endpoints. This proves convexity.
If an exterior component had length greater than two, moving just
beyond its attachment along its first edge would leave length at
least two on each side, giving another point of $C$.

The closed complement of $U$ has length at least two, giving the
lower bound. Group some other directions at its base into a subtree
$S$ containing the base, of length in $[2,L-2]$. Take one of length
at least two if possible, otherwise accumulate lengths until reaching
two, with sum less than four. The complementary directions together
with the base have mass at most their length, so
$\sigma(S)\ge\ell(S)-\delta$. Applying the upper bound by length to
$S\cup U$ gives the result, counting the base atom only in $S$.
\end{proof}

\subsection{An upper bound from a long core}

\begin{lemma}\label{lem:price-long}
If $\operatorname{diam}C\ge10^{-7}$, then $M(s)\le2s+10^{-6}$
for $0<s\le1/2$. If $\operatorname{diam}C\ge2\cdot10^{-15}$, then
$M(0.1)<0.9$.
\end{lemma}
\begin{proof}
Write $\eta=2\cdot10^{-18}$, so $\delta\le3\eta^2$. Suppose
$\operatorname{diam}C\ge h$ where $h=10^{-7}$ or $2\cdot10^{-15}$.
We prove the common estimate
\begin{equation}\label{eq:price-both}
 M(s)\le2s+2h+660\eta/h\qquad(0<s\le1/2).
\end{equation}

\paragraph{Mass near an arc.}
For an arc $[v,w]\subset C$ of length $0<u\le h$, consider the
points projecting to its open interior and within distance
$z=2.5\eta$ of the arc. We claim that their mass is at least
\begin{equation}\label{eq:price-arc}
 u-z.
\end{equation}
Indeed the two closed parts projecting to the endpoints have length
at least two each, by the core condition. Their masses are at most
their lengths. The remaining set thus has mass at least its length
minus $\delta$. Remove the open branches based inside the arc of
length greater than $1/2$, of which there are at most $2L$.
By Lemma~\ref{lem:length-core} the remaining mass is at least the
remaining length minus $(1+2L)\delta$. The latter length is less
than two, since this set fits in the ball of radius $(1+h)/2$ about
the midpoint and \eqref{eq:price-upper} bounds its mass by $1.51$.
Fewer than $2/z$ remaining branches have height greater than $z$.
After removing these as well, the set still contains the open arc
and lies within distance $z$ of it. Its mass is at least
$u-\delta(1+2L+2/z)>u-z$.

\paragraph{A bound on the cost of a cover.}
Suppose a closed subtree $S$ has length $l\ge1$ and mass $m\ge l-\delta$.
Let $0<q\le\min(1,l/2)$, with either $q=1$ or $S$ contained in a
ball of radius $q$. Put $d=1-q$ and $e=(2-l)_+$. Lemma~\ref{th:6}
and the bound $M(s)\ge m$ for $q<s<1$ give
\begin{equation}\label{eq:price-slack}
 0\le F(q)-q^2m/l\le 1-md-q^2m/l
 \le ed-d^2+\delta\le e^2/4+\delta ,
\end{equation}
where $d+q^2/l\le1$. In particular $d\le e+2\eta$.

\paragraph{A direction of length nearly two.}
Choose an endpoint $v$ of a diameter of $C$. Just one direction
there continues into $C$, so the others have total length at least
two. Put
\[
 t=160\eta,\qquad p=75\eta,\qquad \xi=6\eta.
\]
We show that one exterior direction has length at least $2-t$.
Otherwise take an inclusion-minimal collection of exterior directions
of total length $l\ge2-p$, forming $S$ together with $v$. There are
at least two directions and $l<4$. The complementary subtree gives
$m=\sigma(S)\ge l-\delta$. At least two directions of $S$ at $v$
have height greater than $\xi$. Indeed, otherwise its diameter is
at most $2-t+\xi$, by considering paths within a direction and paths
through $v$. With $a=(t-\xi)/2=77\eta$, Lemma~\ref{lem:balls}
and \eqref{eq:price-upper} would give
\[
 m\le M(1-a)\le2-a+\delta/(8a)<2-p-\delta .
\]

Split off one direction against the others. Both sides have length
less than $2-p$ by minimality. Take $A,B$ from Lemma~\ref{lem:split}
and $q=\min(1,A+B)$. Then $3A+B=l$, $A\le1-p/2$, and $q$ satisfies
the hypotheses of \eqref{eq:price-slack}. Thus $q-A\ge g$ where
\[
 g=\begin{cases}
 35\eta &\text{if }l\ge2,\\
 1/4 &\text{if }l<2 .
 \end{cases}
\]
Indeed in the first case $q\ge1-2\eta$, and in the second
$q\ge1-p-2\eta$ and $A\le l/3<2/3$.

For $y$ uniform on $(0,1)$ take radii
\[
 R_1=A+y(q-A),\qquad R_2=A-y(q-B).
\]
They cover $S$ with suitable centres by Lemma~\ref{lem:split},
since $y(q-A)\le B$ and $R_2\ge B-y(q-A)$. Put
$Z=M(R_1)+M(R_2)-m$, $H(u)=F(u)-u^2m/l$ and $c=A+B-q$.
The mass bound gives $H\ge0$ on $[0,q]$. Since
$2\E(R_1+R_2)=3A+B=l$, direct integration gives
\begin{equation}\label{eq:price-excess}
 \begin{aligned}
 0\le\E Z
 &=\frac{H(q)-H(A)}{q-A}+\frac{H(A)-H(c)}{q-B}\\
 &\le\frac{H(q)}{q-A}\le\frac{e^2/4+\delta}{g}<\eta/10.
 \end{aligned}
\end{equation}
Here $q-A\le q-B$, and $H(q)$ is bounded by~\eqref{eq:price-slack}.
For the last inequality use $e=0$ when $l\ge2$ and $e\le p$ otherwise.

Except on a set of probability at most $5\xi/g$, we can place the
two balls to cover $S$ so that one contains $v$ with margin at least
$\xi$, meaning its radius exceeds its centre's distance to $v$ by at
least $\xi$. Indeed, in a cover lacking this margin, every point
at depth at least $\xi$ must be covered from its own direction.
There are then exactly two directions of height greater than $\xi$,
with one centre in each. Adding $2\xi$ to each radius covers its
entire closed direction, since a point at depth $\xi$ is already
covered by that ball. Ordering the half-diameters of these closed
directions as $H_1\ge H_2$ gives $R_i\ge H_i-2\xi$. If both
$R_i\ge H_i$ and $R_1\ge H_1+\xi$, recenter at the two diameter
midpoints. The first ball then also covers all directions of height
at most $\xi$ and has the desired margin. Thus it suffices to exclude
$R_i\in[H_i-2\xi,H_i)$ for either $i$ and
$R_1\in[H_1,H_1+\xi)$. Each radius has density at most $1/g$.

This margin captures mass outside $S$ along the initial core arc
of length $\xi-z$ from $v$. Consequently \eqref{eq:price-arc} gives
\[
 \E Z\ge(1-5\xi/g)(\xi-2z)\ge\eta/7,
\]
contradicting \eqref{eq:price-excess}. The lower bound uses only
the existence of the placements for the indicated radii.

\paragraph{Translating the price.}
Now take for $S$ the single closed exterior direction just found,
with $l=2-e$, $0\le e\le t$, and $m\ge l-\delta$. Let
$D=\operatorname{diam}S$ and $b=l-D$. At $q=D/2$ we have
$d=(e+b)/2$, so \eqref{eq:price-slack} gives
\[
 b^2\le e^2+4\delta\le(160^2+12)\eta^2<161^2\eta^2,
 \qquad b<161\eta.
\]
Identify a diameter with $[0,D]$, orienting it so that $v$ projects
to $y\le D/2$. Let $P_x$ consist of the points of $S$ projecting to
$[0,x]$, and put $A(x)=\sigma(P_x)$, $Q(x)=M(x/2)$. The parts
projecting to $[0,x]$ and $[x,D]$ have diameters at most $x+b$
and $D-x+b$ respectively, by length. Hence for $b<x<D-b$,
\[
 G(x):=Q(x+b)+Q(D-x+b)-m\ge\max(0,Q(x)-A(x)).
\]
Since $Q(w)\ge m$ for $D<w<2$ and $\int_0^2 Q\le2$,
\begin{align*}
 \int_b^{D-b}G(x)\,dx
 &=2\int_{2b}^D Q(w)\,dw-(D-2b)m\\
 &\le4-m(2+e-b)\le t^2+2b+3\delta<323\eta .
\end{align*}

If $y\ge h$, consider $1+h\le x\le2-h$. This interval lies in
$(b,D-b)$ since $t+2b<h$. A ball of radius $(x+b)/2$ covering
$P_x$ has its centre within $b/2$ of the midpoint of $[0,x]$,
since it covers both ends. As $y\le D/2\le1$ and $v$ lies within
$b$ of its projection, the ball has margin at least
$\min(y,x-y)-b\ge h-b$.
The ball therefore captures extra mass at least $h-b-2z$
by \eqref{eq:price-arc}, using the initial core arc of length
$h-b-z$. Thus $G(x)$ is at least this large throughout the interval.
Since $1000\eta\le h\le10^{-7}$, this gives an integral of at least
$(1-2h)(h-b-2z)>400\eta$, a contradiction. Hence $y<h$.

For $h\le x<2-h$ we have $v\in P_x$ and $x<D-b$.
Adjoin to $P_x$ the same set outside $S$ along the initial core
arc of length $h-b-z$. Its points are within $h-b$ of $v$, so
the union has diameter at most $x+h$. It follows that
\[
 Q(x+h)\ge A(x)+h-b-2z .
\]
For $0<x_0\le1$ let $X=\max(x_0,h)$. Integrating and using
$A(x)\ge Q(x)-G(x)$ gives
\begin{align*}
 (2-h-X)(h-b-2z)-323\eta
 &\le\int_X^{2-h}\bigl(Q(x+h)-Q(x)\bigr)\,dx\\
 &\le 2h-hQ(x_0).
\end{align*}
Indeed the initial interval of length $h$ costs at least $hQ(x_0)$,
and \eqref{eq:price-upper} bounds the integral on the final interval
by $2h-h^2/2+2\delta/L\le2h$. Using $X\le x_0+h$ and
$323+2(161+5)<660$ proves \eqref{eq:price-both}
at $s=x_0/2$.
\end{proof}

\subsection{A lower bound from a short core}

\begin{lemma}\label{lem:price-short}
Suppose $\operatorname{diam}C<h$, with $h=10^{-7}$ or $2\cdot10^{-15}$,
and put $\tau=4h$. In each component of $T\setminus C$ call a point
deep if its distance from the attachment is at least $1-\tau$.
The total mass outside the deep sets, including the core, is at
most two. If also $L\ge10^{15}$, then
\[
 \int_0^1(1-M(s))_+\,ds\le24\tau.
\]
\end{lemma}
\begin{proof}
All points outside the deep sets lie in a ball of radius $1-3h$
about any point of $C$. Its mass is at most two by
\eqref{eq:price-upper}, since $\delta/L<(3h)^2$.
Suppose now that $L\ge10^{15}$. Some component of length $a$ has
deep set $Y$ of mass at least $(1-\tau)a$, since otherwise the
total mass would be at most $2+(1-\tau)L<L-\delta$ by $\tau L\ge4$.

Take $x,y\in Y$ realizing its diameter $2J$, possibly zero. The hull
of $x,y$ and the attachment has length $J$ plus the mean of their
depths from the attachment. Hence $1+J-\tau\le a\le2$ and $J\le1$.
For $J\le1-\tau$, a ball about the diameter midpoint gives
$(1-\tau)a\le1+J+\tau$ by \eqref{eq:price-upper}, taking a limit
if $J=0$. Thus $a-1+\tau-J\le4\tau$, which also follows from
$a\le2$ if $J>1-\tau$.

Let $o$ be the attachment. For any $q\in Y$, interchange $x,y$ if
necessary so that the projection of $q$ onto their hull with $o$
lies on $[o,x]$. Write $u,v,w$ for the depths of $x,y,q$ and $\rho$
for the distance of $q$ from that hull. Since
$a\ge J+(u+v)/2+\rho$,
\[
 d(q,x)=u-w+2\rho\le2(a-J)-v-w
 \le2(a-1+\tau-J)\le8\tau.
\]
Thus the balls of radius $8\tau$ about $x,y$ cover $Y$.

Now $\sigma(Y)\ge(1-\tau)a\ge1+J-3\tau$. For $s>8\tau$ we have
$M(s)\ge\sigma(Y)/2$, and for $s>J$ we have $M(s)\ge\sigma(Y)$.
Integration gives
\[
 1\ge(1-J/2-4\tau)(1+J-3\tau)
 \ge1+J(1-J)/2-10\tau,
\]
where for $J<8\tau$ the bound $(1-J)\sigma(Y)$ alone suffices.
Thus $J(1-J)/2\le10\tau$. Above $8\tau$ and below $J$, the
negative part of $M-1$ is at most $(1-J+3\tau)/2$; above $J$ it
is at most $3\tau$. Therefore
\[
 \int_0^1(1-M(s))_+\,ds
 \le8\tau+\frac J2(1-J+3\tau)+3\tau\le24\tau.
\]
\end{proof}


\clearpage
\begin{thebibliography}{9}
\bibitem{BJR}
A.~Bonato, J.~Janssen and E.~Roshanbin.
\href{https://arxiv.org/abs/1507.06524v1}{How to burn a graph}.
\emph{Internet Math.} \textbf{12} (2016), 85--100.

\bibitem{CMO}
D.~Cox, M.~E.~Messinger and K.~Ojakian.
\href{https://ajc.maths.uq.edu.au/pdf/93/ajc_v93_p090.pdf}{Burning sufficiently large $p$-caterpillars for a fixed $p$}.
\emph{Australas. J. Combin.} \textbf{93} (2025), 90--110.

\bibitem{NT}
S.~Norin and J.~Turcotte.
\href{https://arxiv.org/abs/2207.04035v1}{The burning number conjecture holds asymptotically}.
\emph{J. Combin. Theory Ser. B} \textbf{168} (2024), 208--235.

\bibitem{Tamir}
A.~Tamir. A class of balanced matrices arising from location problems.
\emph{SIAM J. Algebraic Discrete Methods} \textbf{4} (1983), 363--370.

\bibitem{TT}
T.~S.~Tan and W.~C.~Teh.
\href{https://arxiv.org/abs/1910.04399}{Graph burning: tight bounds on the burning numbers of path forests and spiders}.
\emph{Appl. Math. Comput.} \textbf{385} (2020), 125447.

\bibitem{WL}
Q.~Wu and Y.~Lu.
Exact random covers of metric trees: balanced rounding, duality, and
sharp thresholds. Preprint,
\href{https://arxiv.org/abs/2608.18967v1}{arXiv:2608.18967v1} (2026).
\end{thebibliography}
\end{document}